\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stable monoid units from loops of row operations},
  pdfauthor={Fereydoun Memarzanjany}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\act}[2]{{}^{#1}\!#2}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\mathrm{ev}}

\allowdisplaybreaks[1]
\begin{document}
\raggedbottom
\title[Stable monoid units from loops]{Stable monoid units from loops of row operations}
\author{Fereydoun Memarzanjany}

\subjclass[2020]{Primary 20F05, 20E06; Secondary 20E05, 20F28}
\keywords{Andrews--Curtis moves, balanced presentations, free products, stable monoid units, Fouxe--Rabinovitch theorem}
\date{2 January 2027}
\begin{abstract}
Over any coefficient group $G$, exact tuples in free products of $G$ with finitely generated free groups form a commutative monoid $M(G)$ under disjoint union modulo row inversions, single-row conjugations, right row products, fresh basis stabilization, and projection-preserving ambient automorphisms fixing $G$. Adjoining an infinite cyclic translation letter $t$ commuting with $G$, we study closed paths of ordinary row operations on a basis of size $k$ and identify loops inducing the same formal substitution on free row symbols. Truncating a loop of $m$ products with path-dependent displacement bound $R$ constructs inverse exact representatives and an ordinary path from a basis of size $N=k(8R+1)$, restoring $k(4R+1)$ basis rows in at most $(8R+1)m+3(N-1)$ products. This map descends to a surjective homomorphism onto the unit group of $M(G)$. Conversely, an ordinary inverse witness of $c$ products yields a realizing loop of $2c$ products. No unit recognition procedure is implied.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can two disjoint lists of relations cancel after one adds auxiliary generators and relations? A cancellation carries more information than either list alone. We study how to encode such a witness by a closed sequence of row operations, and how many row products it takes to recover a cancellation from a loop.

Let $G$ be an arbitrary group. For a finite list $X=(x_1,\dots,x_n)$ ($n\ge 0$) of distinct free letters disjoint from $G$, write $G*F(X)$ for the free product of $G$ with the free group $F(X)$ freely generated by $X$, and let $\pi_X\colon G*F(X)\to G$ denote the canonical projection fixing $G$ pointwise and sending every letter of $X$ to $1$. An ordered $n$-tuple $W=(w_1,\dots,w_n)$ of elements of $G*F(X)$ is \emph{exact} over $G$ if its normal closure $\nc{W}_{G*F(X)}$ equals $\ker(\pi_X)$; in particular, every entry $w_i$ lies in $\ker(\pi_X)$.

When $G=\{1\}$ is the trivial group, an exact $n$-tuple in $F(X)$ is a balanced presentation of the trivial group~\cite[pp.~192--193]{AndrewsCurtis1965}.

On tuples in an ambient group $H$, an elementary \emph{ordinary move} inverts one row ($w_i\mapsto w_i^{-1}$), conjugates one row by an arbitrary element $h\in H$ ($w_i\mapsto \act{h}{w_i}=h w_i h^{-1}$), or multiplies one row on the right by a distinct row ($w_i\mapsto w_i w_j$ with $j\ne i$). An \emph{ordinary path} is a finite sequence of elementary ordinary moves, and its \emph{product cost} is the number of right-product moves in the sequence; inversions and arbitrary single-row conjugations cost zero products regardless of the word length of the conjugator. Signed right products $w_i\mapsto w_i w_j^{-1}$ ($j\ne i$) cost one product by inverting donor row $j$ before and after multiplication, and left products $w_i\mapsto w_j^{\pm 1} w_i$ cost one product by inverting row $i$ before and after a signed right product.

Swapping two distinct rows $(u,v)$ costs three products via the six-step elementary sequence
\begin{align}
  (u,v)&\to(uv,v)\to(v^{-1}u^{-1},v)\to(v^{-1}u^{-1},u^{-1})\notag\\
       &\to(v^{-1}u^{-1},u)\to(v^{-1},u)\to(v,u),\label{eq:swap}
\end{align}
where the successive moves multiply the first row, invert it, multiply the second row, invert it, multiply the first row and invert it. Each product uses the other row as donor.

To pass from ordinary equivalence to stable classes over $G$, allow in addition adjoining a fresh letter $z\notin X$ together with the row $z$ itself, deleting such an isolated single-letter basis pair, alphabet bijections fixing $G$, and simultaneous application of any automorphism $\theta\in\Aut(G*F(X))$ that fixes $G$ pointwise and satisfies $\pi_X\circ\theta=\pi_X$. Write $M(G)$ for the set of resulting stable equivalence classes of exact tuples over $G$. Addition on $M(G)$ is induced by choosing disjoint free alphabets and concatenating tuples: because every allowed operation on one summand extends by the identity on disjoint free letters and rows, $M(G)$ is a commutative monoid whose zero element $0$ is represented by any free basis tuple (including the empty tuple). A \emph{unit} of $M(G)$ is a class $u\in M(G)$ admitting an additive inverse $-u\in M(G)$ with $u+(-u)=0$; such an inverse is unique, and the units form an abelian group $U(M(G))$.

To describe $U(M(G))$ in terms of closed sequences of ordinary row operations, fix an integer $k\ge 1$ and form the group
\begin{equation}\label{eq:gamma}
  \Gamma_k = \bigl(G\times\gen{t}\bigr) * F(x_1,\dots,x_k),
\end{equation}
where $\gen{t}\cong\Z$ is infinite cyclic, the translation letter $t$ commutes elementwise with $G$, and there are no further relations involving the free letters $x_1,\dots,x_k$. A \emph{loop} of rank $k$ over $G$ is a finite ordinary path $g$ in $\Gamma_k$ from the ordered basis tuple $x=(x_1,\dots,x_k)$ back to $x$. For its \emph{effect}, adjoin $k$ fresh formal row symbols $Y_k=(y_1,\dots,y_k)$ freely to $\Gamma_k$ and execute the exact same sequence of moves starting from $y=(y_1,\dots,y_k)$ in $\Gamma_k*F(y_1,\dots,y_k)$ with the same conjugators in $\Gamma_k$. The resulting formal row words define an automorphism $\Phi_g\in\Aut(\Gamma_k*F(Y_k))$ fixing $\Gamma_k$ pointwise. Identifying loops of equal effect, path concatenation and path reversal make the set $\mathcal{L}_k(G)$ of loop effects into a group, with automorphism composition read in path order ($\Phi_{g_1 g_2}=\Phi_{g_1}\circ\Phi_{g_2}$). Adjoining an unused free letter $x_{k+1}$ and untouched row $k+1$ gives injective homomorphisms $\mathcal{L}_k(G)\hookrightarrow\mathcal{L}_{k+1}(G)$, whose increasing union we write as $\mathcal{L}(G)=\varinjlim_{k\ge 1}\mathcal{L}_k(G)$.

\begin{theorem}\label{thm:main}
For every group $G$, there is a surjective group homomorphism
\[
  T\colon \mathcal{L}(G)\longrightarrow U(M(G))
\]
from the increasing union of loop-effect groups onto the group of units of $M(G)$. For any loop $g$ of rank $k\ge 1$, the finite-cut construction in Section~\ref{sec:cut} produces two balanced exact tuples $P$ and $Q$ over $G$ on disjoint alphabets of size $2kR$ representing $T([g])$ and $-T([g])$, together with an ordinary path from a free basis of size $N=k(8R+1)$ to $(P,Q)$ with $k(4R+1)$ additional basis rows restored. If $m$ right products occur in the loop $g$, then the number of right products in that ordinary path is at most
\begin{equation}\label{eq:budget}
  (8R+1)m + 3(N-1),\qquad N = k(8R+1),
\end{equation}
where $R$ is the path-dependent displacement bound of Definition~\ref{def:cut-parameters} and no term charges for the written lengths of conjugators. Conversely, given an ordinary path of $c$ right products from a free basis to two disjoint inverse exact representatives over $G$, there is a loop of $2c$ right products realizing either prescribed class by choice of order. In the empty case use an untouched rank-one loop.
\end{theorem}

\begin{remark}\label{rem:scope}
Four features of Theorem~\ref{thm:main} govern its interpretation and scope:
\begin{enumerate}
\item \emph{Effect invariance versus path-dependent cost.} The stable class $T([g])\in U(M(G))$ depends solely on the formal effect $\Phi_g$ of the loop on free row symbols, whereas the displacement bound $R$, the alphabet size $2kR$ of the constructed representatives $P,Q$, and the product budget~\eqref{eq:budget} depend on the chosen path $g$ and its conjugator displacements.
\item \emph{Constructed versus prescribed representatives.} The ordinary path of product cost at most $(8R+1)m+3(N-1)$ certifies invertibility of the constructed end-block tuples $P$ and $Q$. Applying this certificate to a prescribed exact tuple $P_0$ representing $T([g])$ requires separate stable-equivalence evidence identifying $[P_0]$ with $[P]$ in $M(G)$. Even a supplied stable identification need not be an ordinary path of the stated cost. The cost of turning stable equivalences into ordinary paths with padding is outside this estimate.
\item \emph{Coefficient equalities.} Over an arbitrary coefficient group $G$, checking a finite ordinary witness path in $G*F(X)$ requires any equalities in $G$ used during free-product word reduction to be supplied or independently justified. A displacement upper bound can always use the written letters before reduction. This avoids assuming a word-problem algorithm for $G$.
\item \emph{Absence of recognition and tuple-only bounds.} The construction provides no a priori bound on the size of an inverse partner or on the length or displacement of a realizing loop in terms of an input tuple alone. It supplies no decision procedure for recognizing units of $M(G)$, for testing whether $T([g])=0$, or for deciding ordinary or stable Andrews--Curtis triviality. We do not determine whether $U(M(G))$ vanishes, even for $G=\{1\}$.
\end{enumerate}
\end{remark}

\subsection{Context and relation to prior work}\label{subsec:context}

There are two useful analogies for the cut. Given an invertible Laurent matrix, Bass, Heller and Swan first shift it by a power of the variable so it preserves the polynomial half-line. Its cokernel there is finitely generated projective over the ground ring. Subtracting the corresponding free class compensates for the shift~\cite[\S5, pp.~74--75]{BassHellerSwan1964}. In topology, Gabai~\cite[Theorem~0.1 and Proposition~1.9, pp.~1--4]{Gabai2022} relates Mazur's construction to smooth Schoenflies balls. For diffeomorphisms of $S^1\times S^3$ homotopic to the identity, the group of $S$-equivalence classes identifies with the group of these balls under boundary connected sum. The sphere comes from the image of a slice under a lift to $\mathbb R\times S^3$. Here truncation of a row path will leave two algebraic end blocks.

For group presentations there are two difficulties. A conjugator can contain an arbitrarily long word in the free letters even when all its translation displacements are small. Clearing the middle letters one occurrence at a time could therefore cost arbitrarily many products. In Section~\ref{sec:cut} we take a margin $R=3r$ and use the interval $[-R,B+R]$ with $B=6R$. A row disturbed near the cut at $0$ involves only levels below $2r$. The middle letters lie strictly above $2r$, even after their final shifts. Between those regions the rows already hold distinct single letters. The same separation at $B$ isolates the middle without any cleaning products.

The second difficulty is descent to formal effects. Even a sequence of elementary Laurent row additions with identity matrix can leave nontrivial determinants at the two ends (Remark~\ref{rem:nonformal-descent}). In our group setting the needed generation statement is Lemma~\ref{lem:effect}. It is crucial that one can keep all actual letters in the finite window as constants while handling a separate finite alphabet of formal symbols. This gives a decomposable distinguished factor even for trivial $G$. We use the form of the Fouxe--Rabinovitch theorem stated by Escalier and Horbez~\cite[Theorem~2.14, p.~14]{EscalierHorbez2026}. Compare the indecomposability assumptions in the classical treatment~\cite[introduction and \S1]{FouxeRabinovitch1941}.

For free coefficients Roman'kov~\cite[\S2, (2.1), p.~5]{Romankov2023} describes formal Andrews--Curtis automorphisms. Gilman and Myasnikov~\cite[pp.~7:2--7:3, Theorem~2.1]{GilmanMyasnikov2025} prove faithfulness on each nontrivial orbit for torsion-free non-elementary hyperbolic groups and at least two rows. For $G=1$ and $k\ge2$, evaluation identifies $\mathcal L_k(1)$ with the stabilizer of $x$ in their full Andrews--Curtis group on $\Gamma_k^k$, acting on the right in path order. Indeed, $\Gamma_k$ is then nonabelian free, so evaluation distinguishes formal effects by~\cite[Theorem~3.3]{GilmanMyasnikov2025}. Our proof does not use this identification. The group $\Gamma_k$ may have torsion and our construction also covers $k=1$.

Lackenby~\cite[Theorem~1.2, p.~2]{Lackenby2026} bounds stable move counts for thickenable presentations of the trivial group. Here the input is a loop or an ordinary path and the cost counts only products. Sadofschi Costa~\cite[Theorem~B, p.~2]{Sadofschi2026} separates stabilized pairs normally generating a coefficient group. Our exact tuples instead normally generate the kernel of a projection that retains the entire coefficient group.

Section~\ref{sec:methods} records the research methodology, division of human and AI contributions, and verification boundaries. Section~\ref{sec:reductions} sets up the monoid $M(G)$ and proves the projection-preserving generation lemma (Lemma~\ref{lem:effect}) and spare-pair stabilization reduction (Lemma~\ref{lem:spares}). Section~\ref{sec:cut} develops the unwrapped kernel dynamics, the three-zone margin $R=3r$, exactness and balance of the end blocks, the product budget~\eqref{eq:budget}, and cut independence. Section~\ref{sec:hom} establishes additivity under shifted reindexing, identity-effect descent, reversal, and the $2c$-product converse, and exhibits why $[t,G]=1$ is essential. Section~\ref{sec:checks} summarizes the deterministic computational controls and formalization boundaries.

\section{Methodology}\label{sec:methods}

This paper comes from Fereydoun Memarzanjany's AI-assisted project on the Andrews--Curtis problem. The human role documented here is project direction.

\subsection*{Research and drafting}
A December 2026 internal study using Anthropic Claude Opus~5.6 proposed the qualitative loop construction, its converse and its extension to coefficient groups. A separate review in that study supplied the step-dependent cuts, the relative automorphism argument using~\cite[Theorem~2.14]{EscalierHorbez2026}, and the spare-pair argument. It also observed the doubling of the product count in the converse and tested commutation over $S_3$ and the linear example over $\mathbb F_7$. The $S_3$ example uses an exchange construction also studied in the project's separate work on stabilization costs. We give the calculation here.

OpenAI GPT-6.3 Astra via Codex developed the quantitative margin $R=3r$, the resulting bound~\eqref{eq:budget} and the opposite-shift test. Two separate Astra reviews of the short precursor notes clarified the translation, the common margin, the assumptions on the coefficient and symbol groups, and the order of descent and reversal. Google Gemini~4 Carbon expanded the proofs, drafted the first consolidated manuscript, worked on the references and assembled the five Python tests. A further OpenAI GPT-6.3 Astra review of that draft reconstructed the arguments, checked literature and computations, and produced this revision, including the endpoint relabelling argument, the two swap conventions, the linear cut calculation, the exchange example and stronger checks on the computed endpoints. That review concerned the preceding text.

\subsection*{Evidence and data access}
The proofs in Sections~\ref{sec:reductions}--\ref{sec:hom} are mathematical arguments. No part of Theorem~\ref{thm:main} depends on computation. Section~\ref{sec:checks} describes finite checks using Python~3.12.3 and its standard library. The scripts and logs accompany the private review materials. No public data archive is claimed.

There is no Lean proof of this paper. Earlier Lean~4.34.1 work defines a monoid for the absolute problem. Separate Lean~4.37.1 work treats two-row costs with free swaps and related word problems. Those results do not formalize the relative monoid, the loop construction or the product bound here.

\section{Preliminaries and two elementary reductions}\label{sec:reductions}

Throughout the paper, $G$ denotes an arbitrary group, written multiplicatively with identity element $1$, and conjugation is written on the left as $\act{h}{w}=h w h^{-1}$. Free alphabets $X,Y,Z$ are always finite ordered lists of distinct symbols disjoint from $G$; we write $|X|$ for the length of $X$. When $X=()$ is the empty list, $F(\varnothing)=\{1\}$, $G*F(\varnothing)=G$, and $\pi_\varnothing=\id_G$.

\begin{definition}\label{def:monoid}
Let $X=(x_1,\dots,x_n)$ ($n\ge 0$) be a finite list of distinct letters disjoint from $G$, and let $\pi_X\colon G*F(X)\to G$ be the homomorphism fixing $G$ pointwise and mapping $x_i\mapsto 1$ for $1\le i\le n$.
\begin{enumerate}
\item An ordered $n$-tuple $W=(w_1,\dots,w_n)\in(G*F(X))^n$ is \emph{exact} over $G$ if $\nc{W}_{G*F(X)}=\ker(\pi_X)$.
\item On ordered $n$-tuples $W=(w_1,\dots,w_n)$ in any group $\mathcal{H}$, an elementary \emph{ordinary move} replaces a single entry $w_i$ ($1\le i\le n$) by $w_i^{-1}$ (\emph{inversion}), by $\act{h}{w_i}=h w_i h^{-1}$ for some $h\in\mathcal{H}$ (\emph{conjugation}), or by $w_i w_j$ for some index $j\ne i$ (\emph{right product}, with \emph{recipient} $i$ and \emph{donor} $j$). An \emph{ordinary path} $\beta\colon W\leadsto W'$ in $\mathcal{H}$ is a finite sequence of elementary ordinary moves carrying $W$ to $W'$, and its \emph{product cost} is the number of right-product steps in $\beta$.
\item \emph{Stable equivalence} on exact tuples over $G$ is the equivalence relation generated by:
\begin{enumerate}
\item[(i)] elementary ordinary moves in $G*F(X)$;
\item[(ii)] \emph{stabilization} $W\mapsto(W,z)$ adjoining a fresh letter $z\notin X$ (disjoint from $G$) together with the row $z\in G*F(X,z)$, and its inverse \emph{destabilization} $(W,z)\mapsto W$ when $W\in(G*F(X))^n$;
\item[(iii)] \emph{alphabet renaming} via the isomorphism $G*F(X)\xrightarrow{\sim}G*F(X')$ fixing $G$ pointwise and induced by a bijection $X\to X'$; and
\item[(iv)] \emph{projection-preserving ambient automorphisms} $W\mapsto\theta(W)=(\theta(w_1),\dots,\theta(w_n))$ for any $\theta\in\Aut(G*F(X))$ such that $\theta|_G=\id_G$ and $\pi_X\circ\theta=\pi_X$.
\end{enumerate}
\item Denote by $M(G)$ the set of stable equivalence classes $\lbrack W\rbrack$ of exact tuples over $G$. For classes $u=\lbrack U\rbrack$ and $v=\lbrack V\rbrack$, choose representatives $U\in(G*F(X))^{|X|}$ and $V\in(G*F(Z))^{|Z|}$ on disjoint alphabets $X\cap Z=\varnothing$ and set $u+v=\lbrack(U,V)\rbrack$ over $(X,Z)$. Denote by $U(M(G))=\{u\in M(G):\exists v\in M(G),\ u+v=0\}$ the abelian group of units of $M(G)$, where $0=\lbrack()\rbrack=\lbrack X\rbrack$.
\end{enumerate}
\end{definition}

Each generator of stable equivalence preserves exactness: ordinary moves preserve $\nc{W}_{G*F(X)}$; stabilization satisfies $\nc{W,z}_{G*F(X,z)}=\nc{\ker(\pi_X),z}_{G*F(X,z)}=\ker(\pi_{X,z})$, while retracting $z\mapsto 1$ gives destabilization; and any $\theta\in\Aut(G*F(X))$ with $\pi_X\circ\theta=\pi_X$ satisfies $\theta(\ker\pi_X)=\ker\pi_X$. Addition on $M(G)$ is well defined, associative, and commutative with identity $0$, because operations on $G*F(X)$ extend by the identity on $F(Z)$ and exchanging $(X,Z)$ with $(Z,X)$ combines an alphabet bijection with row swaps.

\begin{lemma}\label{lem:derived}
Let $\mathcal{H}$ be any group and $W=(w_1,\dots,w_n)\in\mathcal{H}^n$.
\begin{enumerate}
\item For $1\le i,j\le n$ with $j\ne i$, any $\varepsilon\in\{\pm 1\}$, and any $h\in\mathcal{H}$, replacing $w_i$ by $w_i(\act{h}{w_j^\varepsilon})$ or by $(\act{h}{w_j^\varepsilon})w_i$ while leaving all other rows unchanged is achievable by an ordinary path of product cost $1$.
\item Swapping two distinct rows costs $3$ products via~\eqref{eq:swap}, and any permutation of $n\ge 1$ rows is achievable by an ordinary path of product cost at most $3(n-1)$.
\item Every ordinary path $\beta\colon W\leadsto W'$ of product cost $c$ admits a reversed ordinary path $\beta^{-1}\colon W'\leadsto W$ of product cost $c$.
\item If $W_0$ is a sub-tuple of $W$ and row $i$ lies outside $W_0$, then for every $u\in\nc{W_0}_{\mathcal{H}}$ there is an ordinary path replacing $w_i$ by $w_i u$ (or by $u w_i$) and restoring all other rows.
\item For any group homomorphism $\psi\colon\mathcal{H}\to\mathcal{H}'$, pushing each step of an ordinary path $\beta\colon W\leadsto W'$ forward by $\psi$ yields an ordinary path $\psi(\beta)\colon\psi(W)\leadsto\psi(W')$ in $\mathcal{H}'$ of the same product cost.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), to obtain $w_i(\act{h}{w_j^\varepsilon})$ with $j\ne i$, invert row $j$ if $\varepsilon=-1$, conjugate row $j$ by $h$, multiply row $i$ on the right by row $j$ (one right product), conjugate row $j$ by $h^{-1}$, and invert row $j$ if $\varepsilon=-1$; this restores row $j$ to $w_j$. Left multiplication $(\act{h}{w_j^\varepsilon})w_i=(w_i^{-1}(\act{h}{w_j^{-\varepsilon}}))^{-1}$ follows by inverting row $i$ before and after the right-hand update.

For~(2), direct inspection of~\eqref{eq:swap} shows three right products and three inversions; since every permutation in $S_n$ ($n\ge 1$) decomposes as a product of at most $n-1$ transpositions, permuting $n$ rows costs at most $3(n-1)$ products.

For~(3), reverse the step order and invert each elementary move: the inverse of $w_i\mapsto w_i^{-1}$ is itself ($0$ products), the inverse of $w_i\mapsto\act{h}{w_i}$ is conjugation by $h^{-1}$ ($0$ products), and the inverse of $w_i\mapsto w_i w_j$ ($j\ne i$) is the signed right product $w_i\mapsto w_i w_j^{-1}$ ($1$ product by~(1)).

For~(4), expand $u=\prod_{\ell=1}^L\act{h_\ell}{w_{j_\ell}^{\varepsilon_\ell}}$ with $w_{j_\ell}$ in $W_0$ and apply~(1) $L$ times, taking the factors in reverse order for left multiplication. Part~(5) holds because $\psi(w_i^{-1})=\psi(w_i)^{-1}$, $\psi(\act{h}{w_i})=\act{\psi(h)}{\psi(w_i)}$, and $\psi(w_i w_j)=\psi(w_i)\psi(w_j)$ with $j\ne i$ preserved.
\end{proof}

Next we record the precise group structure on formal loop effects. Throughout, automorphisms compose in standard functional order $(\alpha\circ\beta)(z)=\alpha(\beta(z))$.

\begin{definition}
For\label{def:loops} $k\ge 1$, let $\Gamma_k=(G\times\gen{t})*F(x_1,\dots,x_k)$ as in~\eqref{eq:gamma}, with ordered free basis tuple $x=(x_1,\dots,x_k)$, and let $Y_k=(y_1,\dots,y_k)$ be $k$ fresh formal row symbols disjoint from $\Gamma_k$.
\begin{enumerate}
\item For any ordinary path $g$ in $\Gamma_k$ on $k$-tuples, executing the same sequence of moves with the same conjugators in $\Gamma_k$ starting from $y=(y_1,\dots,y_k)$ in $\Gamma_k*F(Y_k)$ produces a $k$-tuple $(w_1(y),\dots,w_k(y))$. The \emph{effect} of $g$ is the unique endomorphism $\Phi_g\colon\Gamma_k*F(Y_k)\to\Gamma_k*F(Y_k)$ fixing $\Gamma_k$ pointwise and sending $y_i\mapsto w_i(y)$ for $1\le i\le k$.
\item A \emph{loop} of rank $k$ over $G$ is an ordinary path $g$ in $\Gamma_k$ from $x$ to $x$. Denote by $\mathcal{L}_k(G)=\{\Phi_g:g\text{ is a loop of rank }k\text{ over }G\}$ the set of loop effects of rank $k$, and write $\lbrack g\rbrack=\Phi_g$ for the effect class of $g$.
\item For $k\ge 1$, let $\iota_k$ map each loop $g$ of rank $k$ to the loop of rank $k+1$ executing the same moves on rows $1,\dots,k$ (via $\Gamma_k\hookrightarrow\Gamma_{k+1}$) while leaving row $k+1$ untouched at $x_{k+1}$. Define $\mathcal{L}(G)=\varinjlim_{k\ge 1}\mathcal{L}_k(G)$ along the induced maps $\iota_k\colon\mathcal{L}_k(G)\to\mathcal{L}_{k+1}(G)$.
\end{enumerate}
\end{definition}

Let us verify that $\Phi_{g_1 g_2}=\Phi_{g_1}\circ\Phi_{g_2}$ (so composition of effects is read in path order) and that $\mathcal{L}_k(G)$ is a group. Suppose after an initial path $g_1$ the formal tuple holds $(\Phi_{g_1}(y_1),\dots,\Phi_{g_1}(y_k))$ where $\Phi_{g_1}$ fixes $\Gamma_k$ pointwise. Applying one elementary move $m$ to this tuple either inverts row $i$ to $\Phi_{g_1}(y_i)^{-1}=\Phi_{g_1}(y_i^{-1})$, multiplies row $i$ on the right by row $j$ to $\Phi_{g_1}(y_i)\Phi_{g_1}(y_j)=\Phi_{g_1}(y_i y_j)$, or conjugates row $i$ by $D\in\Gamma_k$ to $D\Phi_{g_1}(y_i)D^{-1}=\Phi_{g_1}(D y_i D^{-1})$ because $\Phi_{g_1}(D)=D$. In all three cases the updated $i$-th row is $(\Phi_{g_1}\circ\Phi_m)(y_i)$; induction over the steps of $g_2$ yields $\Phi_{g_1 g_2}=\Phi_{g_1}\circ\Phi_{g_2}$. Since each elementary move is invertible by Lemma~\ref{lem:derived}(3), $\Phi_g\in\Aut(\Gamma_k*F(Y_k))$ and $\Phi_{g^{-1}}=\Phi_g^{-1}$.

Moreover, define the projection $\pi_{Y_k}\colon\Gamma_k*F(Y_k)\to\Gamma_k$ ($y_i\mapsto 1$) and the evaluation map $\ev_x\colon\Gamma_k*F(Y_k)\to\Gamma_k$ ($y_i\mapsto x_i$), both fixing $\Gamma_k$ pointwise. For a move sequence $g$ run from $x$, we have $\pi_{Y_k}\circ\Phi_g=\pi_{Y_k}$, and pushing the symbolic execution forward along $\ev_x$ reproduces the execution of $g$ starting from $\ev_x(y)=x$. Hence $g$ is a loop at $x$ if and only if $\ev_x\circ\Phi_g=\ev_x$. If $g_1,g_2$ are loops, then $g_1 g_2$ and $g_1^{-1}$ are loops with $\Phi_{g_1 g_2}=\Phi_{g_1}\circ\Phi_{g_2}$ and $\Phi_{g_1^{-1}}=\Phi_{g_1}^{-1}$, so $\mathcal{L}_k(G)$ is a subgroup of $\Aut(\Gamma_k*F(Y_k))$. Projecting $x_{k+1}\mapsto 1$ and $y_{k+1}\mapsto 1$ shows that $\iota_k\colon\mathcal{L}_k(G)\to\mathcal{L}_{k+1}(G)$ is an injective group homomorphism, making $\mathcal{L}(G)$ a group.

We now prove the two elementary reductions underlying Theorem~\ref{thm:main}. Finiteness of the free alphabet $Y$ in Lemma~\ref{lem:effect} is essential, since simultaneous operations across infinitely many coordinates are not finite products of elementary single-row moves.

\begin{lemma}\label{lem:effect}
For any group $H$ and any finite list $Y=(y_1,\dots,y_n)$ ($n\ge 0$) of distinct free letters disjoint from $H$, every automorphism $\varphi\in\Aut(H*F(Y))$ fixing $H$ pointwise and satisfying $\pi_Y\circ\varphi=\pi_Y$ (where $\pi_Y\colon H*F(Y)\to H$ fixes $H$ and maps each $y_i\mapsto 1$) belongs to the subgroup $E\le\Aut(H*F(Y))$ generated by elementary inversions ($y_i\mapsto y_i^{-1}$), right products between distinct letters ($y_i\mapsto y_i y_j$ for $j\ne i$), and conjugations of single letters by elements of $H$ ($y_i\mapsto\act{a}{y_i}$ for $a\in H$), each fixing $H$ and all other letters of $Y$. Equivalently, $(y_1,\dots,y_n)$ and $(\varphi(y_1),\dots,\varphi(y_n))$ are connected by an ordinary path in $H*F(Y)$ whose conjugators lie in $H$.
\end{lemma}
\begin{proof}
When $n=0$, $H*F(\varnothing)=H$ and $\varphi=\id_H\in E$. Assume $n\ge 1$. Note first that $E$ is a group (since the inverse of $y_i\mapsto y_i y_j$ is generated by $y_j\mapsto y_j^{-1}$ and $y_i\mapsto y_i y_j$) and contains all permutations of the finite list $Y$ by the six-step swap~\eqref{eq:swap}, as well as all left products $y_i\mapsto y_j^{\pm 1} y_i$ ($j\ne i$). The case $H=1$ is the usual Nielsen generation statement~\cite{Nielsen1924}. It also follows from the nontrivial case below. Extend the automorphism by the identity on a new infinite cyclic coefficient factor, apply that case, then kill the new factor throughout the resulting path.

Assume now that $H\ne\{1\}$ and $n\ge 1$. Apply the Fouxe--Rabinovitch theorem~\cite[introduction and \S1]{FouxeRabinovitch1941} in the general formulation of Escalier and Horbez~\cite[Theorem~2.14, p.~14]{EscalierHorbez2026} to the free-product splitting $H*F(y_1,\dots,y_n)$ with a single distinguished factor $G_1=H$; this formulation imposes no freely-indecomposable hypothesis on $H$. Because $\varphi|_H=\id_H$ restricts to a conjugation on $H$, $\varphi$ lies in the subgroup $\Aut(H*F(Y),\{\lbrack H\rbrack\}^{(t)})$ generated by four families of automorphisms:
\begin{enumerate}
\item right transvections fixing $H$ and $y_r$ ($r\ne i$) and mapping $y_i\mapsto y_i g$, where either $g\in H$ or $g=y_\ell^m$ ($\ell\ne i$, $m\in\Z$);
\item partial conjugations $\gamma_v$ fixing $F(Y)$ pointwise and mapping $h\mapsto v h v^{-1}$ for all $h\in H$, where either $v\in H$ or $v=y_\ell^m$ ($1\le\ell\le n$, $m\in\Z$);
\item inversions fixing $H$ and $y_r$ ($r\ne i$) and mapping $y_i\mapsto y_i^{-1}$; and
\item permutations fixing $H$ and mapping $y_i\mapsto y_{\sigma(i)}$ for $\sigma\in S_n$.
\end{enumerate}

For each $u=(u_1,\dots,u_n)\in H^n$, define $D_u\in\Aut(H*F(Y))$ by $D_u|_H=\id_H$ and $D_u(y_r)=y_r u_r$ ($1\le r\le n$), and set $\mathcal{D}=\{D_u:u\in H^n\}$. Since $D_u$ fixes $H$, we have $D_u\circ D_{u'}=D_{u u'}$ and $D_u^{-1}=D_{u^{-1}}$, so $\mathcal{D}$ is a subgroup. Generators of types~(3) and~(4), as well as right transvections in~(1) with $g=y_\ell^m$ ($\ell\ne i$), lie in $E$, whereas right transvections in~(1) with $g\in H$ lie in $\mathcal{D}$. For a partial conjugation $\gamma_v$ in~(2) (or its inverse $\gamma_{v^{-1}}$), let $\mathrm{Ad}_v\in\Inn(H*F(Y))$ be global conjugation $w\mapsto v w v^{-1}$, and define $\psi_v\in\Aut(H*F(Y))$ by $\psi_v|_H=\id_H$ and $\psi_v(y_r)=v^{-1} y_r v$ ($1\le r\le n$). Then $\gamma_v=\mathrm{Ad}_v\circ\psi_v$: indeed, $(\mathrm{Ad}_v\circ\psi_v)(h)=v h v^{-1}$ for $h\in H$ and $(\mathrm{Ad}_v\circ\psi_v)(y_r)=v(v^{-1}y_r v)v^{-1}=y_r$. Because $Y$ is finite, $\psi_v$ is a product of $n$ single-letter $H$-conjugations in $E$ when $v\in H$, and when $v=y_\ell^m$ it fixes $y_\ell$ and conjugates each $y_r$ ($r\ne\ell$) by $y_\ell^{-m}$, which also lies in $E$. Thus every generator (and inverse generator) belongs to $\Inn(H*F(Y))\cdot\gen{E,\mathcal{D}}$.

By normality of $\Inn(H*F(Y))$ in $\Aut(H*F(Y))$, moving all inner automorphisms to the left yields $\varphi=\mathrm{Ad}_w\circ\alpha$ for some $w\in H*F(Y)$ and $\alpha\in\gen{E,\mathcal{D}}$. Every element of $E$ and of $\mathcal{D}$ fixes $H$ pointwise, so $\alpha|_H=\id_H$. Since $\varphi|_H=\id_H$, it follows that $\mathrm{Ad}_w|_H=\id_H$, so $w$ centralizes $H$ in $H*F(Y)$. Because $H\ne\{1\}$ is a free factor of $H*F(Y)$, free-product normal form forces $w\in H$. Indeed, if $w\notin H$, peel off its final $H$-syllable if present. The remaining word ends in a free syllable, so conjugating any nonidentity element of $H$ by $w$ leaves free syllables. Thus $w\in H$, hence $w\in Z(H)\le H$. Consequently $\mathrm{Ad}_w$ fixes $H$ pointwise and conjugates each of the finitely many letters $y_1,\dots,y_n$ by $w\in H$, giving $\mathrm{Ad}_w\in E$ and therefore $\varphi\in\gen{E,\mathcal{D}}$.

We next verify that $\mathcal{D}\cdot E\subseteq E\cdot\mathcal{D}$ under functional composition. Write $\iota_i$ ($y_i\mapsto y_i^{-1}$), $\mu_{i,j}$ ($y_i\mapsto y_i y_j$, $j\ne i$), and $c_{i,a}$ ($y_i\mapsto\act{a}{y_i}$, $a\in H$) for the defining generators of $E$, and let $D_u\in\mathcal{D}$:
\begin{itemize}
\item \emph{Inversion:} $(D_u\circ\iota_i)(y_i)=(y_i u_i)^{-1}=u_i^{-1} y_i^{-1}=(\act{u_i^{-1}}{y_i^{-1}})u_i^{-1}$, while $(D_u\circ\iota_i)(y_r)=y_r u_r$ for $r\ne i$. Setting $v_i=u_i^{-1}$ and $v_r=u_r$ ($r\ne i$), we have $D_u\circ\iota_i=(c_{i,u_i^{-1}}\circ\iota_i)\circ D_v\in E\cdot\mathcal{D}$.
\item \emph{Right product ($j\ne i$):} $(D_u\circ\mu_{i,j})(y_i)=y_i u_i y_j u_j=y_i(\act{u_i}{y_j})(u_i u_j)$, while $(D_u\circ\mu_{i,j})(y_r)=y_r u_r$ for $r\ne i$. Notice that $e=c_{j,u_i}\circ\mu_{i,j}\circ c_{j,u_i^{-1}}\in E$ fixes $H$ and $y_r$ for all $r\ne i$ (including $r=j$) and maps $y_i\mapsto y_i(\act{u_i}{y_j})$, temporarily conjugating donor $y_j$ and restoring it. Setting $v_i=u_i u_j$ and $v_r=u_r$ ($r\ne i$) gives $D_u\circ\mu_{i,j}=e\circ D_v\in E\cdot\mathcal{D}$.
\item \emph{$H$-conjugation ($a\in H$):} $(D_u\circ c_{i,a})(y_i)=a y_i u_i a^{-1}=(\act{a}{y_i})(a u_i a^{-1})$, so $D_u\circ c_{i,a}=c_{i,a}\circ D_v\in E\cdot\mathcal{D}$ where $v_i=\act{a}{u_i}$ and $v_r=u_r$ ($r\ne i$).
\end{itemize}
Because $E$ is generated as a monoid by $\{\iota_i,\mu_{i,j},c_{i,a}\}$ (as $\iota_i^{-1}=\iota_i$, $c_{i,a}^{-1}=c_{i,a^{-1}}$, and $\mu_{i,j}^{-1}=\iota_j\circ\mu_{i,j}\circ\iota_j$) and $\mathcal{D}$ is a subgroup, $\mathcal{D}\cdot E\subseteq E\cdot\mathcal{D}$ implies $\gen{E,\mathcal{D}}=E\cdot\mathcal{D}$. Thus $\varphi=e\circ D_v$ for some $e\in E$ and $v\in H^n$. Every generator of $E$ preserves $\pi_Y$, so $\pi_Y\circ e=\pi_Y$; evaluating $\pi_Y\circ\varphi=\pi_Y$ at $y_i$ gives
\[
  1 = \pi_Y(y_i) = \pi_Y(\varphi(y_i)) = \pi_Y(e(y_i v_i)) = \pi_Y(y_i v_i) = v_i
\]
for every $1\le i\le n$. Hence $D_v=\id$ and $\varphi=e\in E$. The tuple equivalence follows from the path-order correspondence $\Phi_{p_1 p_2}=\Phi_{p_1}\circ\Phi_{p_2}$ applied with $\Gamma_k$ replaced by $H$.
\end{proof}

\begin{lemma}\label{lem:spares}
Stably equivalent exact tuples over $G$ become connected by an ordinary path after suitable finite stabilization on both sides, up to an alphabet bijection fixing $G$. In particular, if $P_0(x)$ on $X$ and $Q_0(z_0)$ on $Z_0$ ($X\cap Z_0=\varnothing$) are exact tuples over $G$ with $\lbrack P_0\rbrack+\lbrack Q_0\rbrack=0$ in $M(G)$, then there exists a finite list $Z_{\mathrm{pad}}$ of fresh letters disjoint from $G$, $X$, and $Z_0$ such that, setting $Z=(Z_0,Z_{\mathrm{pad}})$ and $Q(z)=(Q_0(z_0),Z_{\mathrm{pad}})$, there is an ordinary path in $G*F(X,Z)$ from the free basis $(X,Z)$ to $(P_0(x),Q(z))$.
\end{lemma}
\begin{proof}
First consider a projection-preserving ambient automorphism $\theta\in\Aut(G*F(X))$ acting on an exact $n$-tuple $A(x)=(A_1(x),\dots,A_n(x))$ over $G$, where $X=(x_1,\dots,x_n)$, $\theta|_G=\id_G$, and $\pi_X\circ\theta=\pi_X$. Adjoin $n$ fresh letters $z=(z_1,\dots,z_n)$ disjoint from $G$ and $X$, let $\sigma_{x\to z}\colon G*F(X)\xrightarrow{\sim}G*F(z)$ fix $G$ pointwise and map $x_i\mapsto z_i$, and write $(\theta A)(z)=\sigma_{x\to z}(\theta(A(x)))\in(G*F(z))^n$. Writing $\sim$ for existence of an ordinary path in $G*F(X,z)$ and working componentwise on $n$-blocks, we claim that
\begin{equation}\label{eq:theta-absorb}
\begin{aligned}
  (A(x),z) &\sim \bigl(A(x),\,z^{-1}\theta^{-1}(x)\bigr)\\
           &\sim \bigl((\theta A)(z),\,z^{-1}\theta^{-1}(x)\bigr)\\
           &\sim \bigl((\theta A)(z),\,\theta^{-1}(x)\bigr) \sim \bigl((\theta A)(z),\,x\bigr).
\end{aligned}
\end{equation}
Indeed:
\begin{itemize}
\item For the first step, $\pi_X\circ\theta=\pi_X$ implies $\pi_X(\theta^{-1}(x_i))=\pi_X(x_i)=1$, so $\theta^{-1}(x_i)\in\ker(\pi_X)=\nc{A(x)}_{G*F(X)}$ by exactness of $A(x)$. Invert each $z_i$ to $z_i^{-1}$ and apply Lemma~\ref{lem:derived}(4) holding $A(x)$.
\item For the second step, let $N=\nc{z_1^{-1}\theta^{-1}(x_1),\dots,z_n^{-1}\theta^{-1}(x_n)}_{G*F(X,z)}$, so $\theta^{-1}(x_i)\equiv z_i\pmod{N}$ for $1\le i\le n$. Compare the two homomorphisms $\alpha,\beta\colon G*F(X)\to(G*F(X,z))/N$ given by $\alpha(w)=w\bmod N$ and $\beta(w)=\sigma_{x\to z}(\theta(w))\bmod N$. Both fix $G\bmod N$, and on $\theta^{-1}(x_i)$ we have $\alpha(\theta^{-1}(x_i))=\theta^{-1}(x_i)\bmod N=z_i\bmod N=\beta(\theta^{-1}(x_i))$. Since $\{\theta^{-1}(x_1),\dots,\theta^{-1}(x_n)\}$ and $G$ generate $G*F(X)$, $\alpha=\beta$ everywhere; evaluating at $A_j(x)$ gives $A_j(x)\equiv(\theta A)_j(z)\pmod{N}$ for $1\le j\le n$, so Lemma~\ref{lem:derived}(4) holding $z^{-1}\theta^{-1}(x)$ converts $A(x)$ into $(\theta A)(z)$.
\item For the third step, $\theta(A(x))$ is exact on $X$, so $(\theta A)(z)$ is exact on $z$ and $z_i\in\ker(\pi_z)=\nc{(\theta A)(z)}_{G*F(z)}$; left-multiply $z_i^{-1}\theta^{-1}(x_i)$ by $z_i$ via Lemma~\ref{lem:derived}(4) holding $(\theta A)(z)$.
\item For the fourth step, put $H=G*F(z)$ and extend $\theta^{-1}\in\Aut(G*F(X))$ to $\widetilde{\theta}^{-1}\in\Aut(H*F(X))$ by $\id_H$. Since $X$ is finite, $\widetilde{\theta}^{-1}|_H=\id_H$, and $\pi_{X/H}\circ\widetilde{\theta}^{-1}=\pi_{X/H}$, Lemma~\ref{lem:effect} connects $(\theta^{-1}(x_1),\dots,\theta^{-1}(x_n))$ to $(x_1,\dots,x_n)$ by ordinary moves on the last $n$ rows with conjugators in $H$, leaving $(\theta A)(z)\in H^n$ untouched.
\end{itemize}
To transfer back, put $A'=\theta(A(x))$. Apply the first three steps of~\eqref{eq:theta-absorb} in their displayed order with identity automorphism, starting with the copy of $A'$ on $z$ and spares $x$. This gives
\[
  \bigl((\theta A)(z),\,x\bigr)\sim\bigl((\theta A)(z),\,x^{-1}z\bigr)\sim\bigl(\theta(A(x)),\,x^{-1}z\bigr)\sim\bigl(\theta(A(x)),\,z\bigr).
\]
Thus $(A(x),z)\sim(\theta(A(x)),z)$ by an ordinary path in $G*F(X,z)$.

Now take any finite chain of stable equivalence steps between exact tuples $U$ and $V$. Replace each projection-preserving ambient automorphism step by stabilization with fresh letters, the ordinary path above, and destabilization (a permutation of free letters is itself covered as such an automorphism), and propagate alphabet renamings so that every stabilization along the chain introduces a distinct fresh letter never introduced earlier. Adjoining an unused fresh letter together with its untouched single-letter row commutes past all preceding moves, so move all births to the beginning of the chain. Conversely, once a destabilized letter $z_{\mathrm{del}}$ appears only in its own single-letter row $z_{\mathrm{del}}$, no subsequent move touches $z_{\mathrm{del}}$; retain that pair untouched until the end and use row swaps (Lemma~\ref{lem:derived}(2)) to place the active tuple ahead of the restored single-letter rows. In the special case start the chain at the basis $(X,Z_0)$. The active letters at the end can include newly born ones, with some original letters now isolated. Rename the whole padded path once, identifying the final active alphabet with $(X,Z_0)$ by its prescribed names and the retained isolated letters with a fresh list $Z_{\mathrm{pad}}$. The numbers of births and deaths agree. The renamed initial tuple is a permutation of the basis $(X,Z_0,Z_{\mathrm{pad}})$. Prepend ordinary row swaps and order the final isolated rows accordingly. This gives the asserted ordinary path with the prescribed endpoints.
\end{proof}

\section{An explicit finite cut and the inverse certificate}\label{sec:cut}

Fix $k\ge 1$ and $\Gamma_k=(G\times\gen{t})*F(x_1,\dots,x_k)$. Let $\varepsilon_t\colon\Gamma_k\to\Z$ be the $t$-exponent homomorphism mapping $t\mapsto 1$ and sending $G$ and $x_1,\dots,x_k$ to $0$. For each $1\le i\le k$ and $p\in\Z$, set $x_{i,p}=\act{t^p}{x_i}=t^p x_i t^{-p}\in\ker(\varepsilon_t)$.

\begin{lemma}\label{lem:kernel-unwrap}
The kernel $\ker(\varepsilon_t)$ is isomorphic to the free product
\[
  \ker(\varepsilon_t) = G * F\bigl(x_{i,p} : 1\le i\le k,\ p\in\Z\bigr).
\]
Let $g$ be an ordinary path in $\Gamma_k$ starting at $x=(x_1,\dots,x_k)$, with intermediate $k$-tuples $r=(r_1,\dots,r_k)$. Then $\varepsilon_t(r_i)=0$ at every step. Maintain integer shift counters $s_1,\dots,s_k$, initially $s_i=0$, and index an infinite family of rows in $\ker(\varepsilon_t)$ by $(i,p)\in\{1,\dots,k\}\times\Z$, initially setting row $(i,p)$ to $x_{i,p}$. If at each step of $g$ the following unwrapped rule is executed simultaneously for all $p\in\Z$:
\begin{enumerate}
\item for inversion of row $i$, invert row $(i,p)$ leaving $s_i$ unchanged;
\item for right product on row $i$ with donor $j\ne i$, multiply row $(i,p)$ on the right by row $(j,p+s_j-s_i)$ leaving $s_1,\dots,s_k$ unchanged;
\item for conjugation of row $i$ by $D\in\Gamma_k$ of $t$-exponent $d=\varepsilon_t(D)$, conjugate row $(i,p)$ by the kernel word
\begin{equation}\label{eq:kernel-conj}
  C_{i,p} = t^{p-s_i-d} D t^{s_i-p} \in \ker(\varepsilon_t)
\end{equation}
and then update $s_i$ to $s_i+d$;
\end{enumerate}
then after every step, row $(i,p)$ equals $\act{t^{p-s_i}}{r_i}\in\ker(\varepsilon_t)$, and translates within each single step commute. In particular, conjugation by $t^{\pm 1}$ applies $C_{i,p}=1$ and induces only the counter update $s_i\mapsto s_i\pm 1$, and a loop $g$ ending at $x$ finishes with row $(i,p)$ equal to $x_{i,p-s_i}$ using the final counters $s_i$.
\end{lemma}
\begin{proof}
Let $K_0=G*F(\tilde{x}_{i,p}:1\le i\le k,\,p\in\Z)$, and let $\gen{t}\cong\Z$ act on $K_0$ via the automorphism fixing $G$ pointwise and mapping $\tilde{x}_{i,p}\mapsto\tilde{x}_{i,p+1}$. In the semidirect product $K_0\rtimes\gen{t}$, $t$ commutes with $G$ and satisfies $\tilde{x}_{i,p}=t^p\tilde{x}_{i,0}t^{-p}$ for all $p\in\Z$; eliminating $\tilde{x}_{i,p}$ for $p\ne 0$ recovers the exact presentation of $\Gamma_k=(G\times\gen{t})*F(\tilde{x}_{1,0},\dots,\tilde{x}_{k,0})$, identifying $K_0$ with $\ker(\varepsilon_t)$ via $\tilde{x}_{i,p}\mapsto x_{i,p}$.

Initially $r_i=x_i\in\ker(\varepsilon_t)$, $s_i=0$, and row $(i,p)$ holds $x_{i,p}=\act{t^{p-0}}{r_i}$. Since $\varepsilon_t$ is a homomorphism to an abelian group, $\varepsilon_t(r_i)=0$ is preserved by inversions, products, and arbitrary conjugations in $\Gamma_k$. Within any single step, only rows of one fixed recipient type $i$ are modified: inversions and conjugations act independently at each $p$, while in~(2) we have $j\ne i$, so no recipient $(i,p)$ is a donor $(j,p')$ in that step and updates across distinct $p$ commute. Assuming row $(\ell,q)=\act{t^{q-s_\ell}}{r_\ell}$ before the step:
\begin{itemize}
\item in~(1), $(\act{t^{p-s_i}}{r_i})^{-1}=\act{t^{p-s_i}}{(r_i^{-1})}$;
\item in~(2), $(\act{t^{p-s_i}}{r_i})(\act{t^{(p+s_j-s_i)-s_j}}{r_j})=(\act{t^{p-s_i}}{r_i})(\act{t^{p-s_i}}{r_j})=\act{t^{p-s_i}}{(r_i r_j)}$;
\item in~(3), $\varepsilon_t(C_{i,p})=(p-s_i-d)+d+(s_i-p)=0$ so $C_{i,p}\in\ker(\varepsilon_t)$, and
\[
  C_{i,p}\bigl(t^{p-s_i}r_i t^{s_i-p}\bigr)C_{i,p}^{-1}
  = t^{p-(s_i+d)}(D r_i D^{-1})t^{(s_i+d)-p}
  = \act{t^{p-s_i^{\mathrm{new}}}}{(\act{D}{r_i})},
\]
where $s_i^{\mathrm{new}}=s_i+d$.
\end{itemize}
For $D=t^{\pm 1}$ ($d=\pm 1$), $C_{i,p}=t^{p-s_i\mp 1}t^{\pm 1}t^{s_i-p}=1$. At the end of a loop $g$, $r_i=x_i$, so row $(i,p)$ holds $\act{t^{p-s_i}}{x_i}=x_{i,p-s_i}$.
\end{proof}

Note that in~\eqref{eq:kernel-conj}, writing $D_0=D t^{-d}\in\ker(\varepsilon_t)$ as a word in $G$ and finitely many letters $x_{\ell,h}$ ($h\in\mathcal{H}_D\subset\Z$), we have $C_{i,p}=t^{p-s_i-d}D_0 t^{-(p-s_i-d)}$; because $[t,G]=1$, $C_{i,p}$ is obtained from $D_0$ by leaving every $G$-factor fixed and shifting each letter $x_{\ell,h}$ to $x_{\ell,p-s_i-d+h}$. In particular, the offset $(p-s_i-d+h)-p=h-s_i-d$ from $p$ to any letter index occurring in $C_{i,p}$ is independent of $p$.

\begin{definition}\label{def:cut-parameters}
Let $g$ be a loop of rank $k\ge 1$ over $G$ with $S\ge 0$ elementary steps indexed by $j=1,\dots,S$, of which $m$ steps are right products. Let $s_i^{(j-1)}$ and $s_i^{(j)}$ denote the counter values of row $i$ immediately before and immediately after step $j$ following the full schedule of Lemma~\ref{lem:kernel-unwrap} (with $s_i^{(0)}=0$ and final counters $s_i=s_i^{(S)}$).
\begin{enumerate}
\item For each step $j$, choose integers $a_j,b_j\in\Z$ and define the \emph{step displacement} $d_j\ge 0$ to be $|s_{j'}^{(j-1)}-s_i^{(j-1)}|$ if step $j$ is a right product on recipient $i$ with donor $j'$, to be $\max\{|q-p|:x_{\ell,q}\text{ occurs in the reduced word of }C_{i,p}^{(j)}\}$ if step $j$ is a conjugation on recipient $i$ whose reduced kernel conjugator $C_{i,p}^{(j)}$ contains at least one free letter, and to be $0$ otherwise. A larger integer bound may be used in place of this value, for instance one computed before reduction.
\item Define the \emph{causal radius}, \emph{margin}, \emph{window width}, and \emph{working size} by
\begin{equation}\label{eq:cut-constants}
\begin{gathered}
  r = 1 + \max_{1\le i\le k}|s_i| + \sum_{j=1}^S\bigl(|a_j|+|b_j|+d_j\bigr),\\
  R = 3r,\qquad B = 6R,\qquad N = k(8R+1).
\end{gathered}
\end{equation}
(More generally, any integers $R\ge 3r$ and $B\ge 6R$ are admissible, with working row count $k(B+2R+1)$ reducing to $N=k(8R+1)$ when $B=6R$.)
\item The \emph{finite cut} of $g$ associated to $((a_j,b_j)_{j=1}^S,R,B)$ restricts the working rows and letters to the finite alphabet
\[
  X_{\lbrack -R,B+R\rbrack} = \bigl\{\,x_{i,p} : 1\le i\le k,\ -R\le p\le B+R\,\bigr\}
\]
and executes steps $j=1,\dots,S$ in $G*F(X_{\lbrack -R,B+R\rbrack})$ by updating the counters $s_i^{(j)}$ according to the full schedule while applying the unwrapped operation of Lemma~\ref{lem:kernel-unwrap} at step $j$ only to recipients $(i,p)$ with $a_j\le p\le B+b_j$.
\end{enumerate}
\end{definition}

When standard uniform cuts $a_j=b_j=0$ ($1\le j\le S$) are used to build the quantitative inverse certificate for $g$, equations~\eqref{eq:cut-constants} give the canonical path-dependent margin $R=3(1+\max_i|s_i|+\sum_{j=1}^S d_j)$. Keeping general step offsets $(a_j,b_j)$ in Definition~\ref{def:cut-parameters} allows us to analyze cut independence, loop concatenation, and the converse within a single framework.

\begin{proposition}\label{prop:cut-exactness}
Let $g$ be a loop of rank $k\ge 1$ over $G$ with $m$ right products, and execute its finite cut for any choice of $((a_j,b_j)_{j=1}^S,R,B)$ with $R\ge 3r$ and $B\ge 6R$.
\begin{enumerate}
\item Every recipient, donor, and free letter of every kernel conjugator at every step has level strictly inside $(-r,B+r)\subset\lbrack -R,B+R\rbrack$. At the end of the execution, every free letter $x_{\ell,q}$ occurring in row $(i,p)$ satisfies $|q-p|\le\sum_{j=1}^S d_j<r$, and every row $(i,p)$ with $r\le p\le B-r$ equals the single letter $x_{i,p-s_i}$.
\item Partition the working row indices into the $2kR$ \emph{left rows} $\mathcal{R}_L=\{(i,p):-R\le p\le R-1\}$, the $k(B-2R+1)$ \emph{middle rows} $\mathcal{M}=\{(i,p):R\le p\le B-R\}$, and the $2kR$ \emph{right rows} $\mathcal{R}_R=\{(i,p):B-R+1\le p\le B+R\}$. Then the middle rows hold the $k(B-2R+1)$ distinct single letters
\[
  X_{\mathcal{M}} = \bigl\{\,x_{i,p-s_i} : 1\le i\le k,\ R\le p\le B-R\,\bigr\},
\]
and no letter of $X_{\mathcal{M}}$ occurs in any row of $\mathcal{R}_L$ or $\mathcal{R}_R$.
\item Define the disjoint left and right letter sets
\begin{align*}
  X_L &= \bigl\{\,x_{\ell,q} : 1\le\ell\le k,\ -R\le q\le R-1-s_\ell\,\bigr\},\\
  X_R &= \bigl\{\,x_{\ell,q} : 1\le\ell\le k,\ B-R+1-s_\ell\le q\le B+R\,\bigr\}.
\end{align*}
Then $X_{\lbrack -R,B+R\rbrack}=X_L\sqcup X_{\mathcal{M}}\sqcup X_R$, every row of $\mathcal{R}_L$ lies in $G*F(X_L)$, every row of $\mathcal{R}_R$ lies in $G*F(X_R)$, and the final counters satisfy $\sum_{i=1}^k s_i=0$. Consequently $|X_L|=|X_R|=2kR$, and the resulting $2kR$-tuples $P$ on $X_L$ (from $\mathcal{R}_L$) and $Q$ on $X_R$ (from $\mathcal{R}_R$) are exact over $G$ with $\lbrack P\rbrack+\lbrack Q\rbrack=0$ in $M(G)$.
\item Setting $B=6R$ and $N=k(8R+1)$, adjoining one final permutation of the $N$ rows produces an ordinary path in $G*F(X_L,X_R,X_{\mathcal{M}})$ from the ordered basis $(X_L,X_R,X_{\mathcal{M}})$ to $(P,Q,X_{\mathcal{M}})$, with all $k(4R+1)$ additional basis rows $X_{\mathcal{M}}$ restored in place, using at most $(8R+1)m+3(N-1)$ right products.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), at step $j$ every recipient $p\in\lbrack a_j,B+b_j\rbrack$ satisfies $p\ge -|a_j|>-r$ and $p\le B+|b_j|<B+r$, while any associated donor or conjugator letter has index $q$ with $|q-p|\le d_j$, giving $-(|a_j|+d_j)\le q\le B+|b_j|+d_j$ and hence $q\in(-r,B+r)\subset\lbrack -R,B+R\rbrack$. Thus the finite cut is a genuine ordinary path in $G*F(X_{\lbrack -R,B+R\rbrack})$. By forward induction on $j=0,1,\dots,S$, every letter $x_{\ell,q}$ occurring in row $(i,p)$ after step $j$ satisfies $|q-p|\le\sum_{\nu=1}^j d_\nu$: this holds with bound $0$ at $j=0$, is preserved by untouched rows and inversions, and increases by at most $d_j$ under a right product (triangle inequality through the donor at distance $\le d_j$) or conjugation (letters of $C_{i,p}^{(j)}$ lie within $d_j$ of $p$). Similarly, setting $A_j=\sum_{\nu=1}^j(|a_\nu|+d_\nu)$ and $B_j=B-\sum_{\nu=1}^j(|b_\nu|+d_\nu)$, we have $A_j\ge|a_j|\ge a_j$, $B_j\le B-|b_j|\le B+b_j$, and $\lbrack A_j-d_j,B_j+d_j\rbrack\subseteq\lbrack A_{j-1},B_{j-1}\rbrack$; induction on $j$ therefore shows that every row $(i,p)$ with $A_j\le p\le B_j$ agrees after step $j$ with the uncut execution of Lemma~\ref{lem:kernel-unwrap}. Since $A_S<r$ and $B_S>B-r$ (note $r\le R/3<5R\le B-R<B-r$), every row $(i,p)$ with $r\le p\le B-r$ finishes at $x_{i,p-s_i}$.

For~(2), since $\lbrack R,B-R\rbrack\subseteq\lbrack r,B-r\rbrack$, every middle row $(i,p)\in\mathcal{M}$ ends at the single letter $x_{i,p-s_i}$, and these $k(B-2R+1)$ letters are pairwise distinct because $(i,p-s_i)=(i',p'-s_{i'})$ forces $i=i'$ and $p=p'$. Every letter $x_{\ell,p_0-s_\ell}\in X_{\mathcal{M}}$ ($R\le p_0\le B-R$) has level satisfying
\[
  p_0 - s_\ell \ge R - \max_i|s_i| > 3r - r = 2r,\qquad
  p_0 - s_\ell \le B - R + \max_i|s_i| < B - 2r.
\]
Consider any non-middle row $(i,p)\notin\mathcal{M}$. If $r\le p<R$ or $B-R<p\le B-r$, then by~(1) row $(i,p)$ is already the single letter $x_{i,p-s_i}$, which is distinct from every $x_{\ell,p_0-s_\ell}\in X_{\mathcal{M}}$ because $(i,p)\notin\mathcal{M}$. If instead $-R\le p<r$, every letter $x_{\ell,q}$ in row $(i,p)$ satisfies $q<p+r<2r$, whereas if $B-r<p\le B+R$, every letter satisfies $q>p-r>B-2r$. In all cases, no letter of $X_{\mathcal{M}}$ occurs in any row outside $\mathcal{M}$.

For~(3), $|s_\ell|<r\le R/3$ implies $-R<R-1-s_\ell$ and $B-R+1-s_\ell<B+R$, so for each type $\ell$ the intervals $\lbrack -R,R-1-s_\ell\rbrack$, $\lbrack R-s_\ell,B-R-s_\ell\rbrack$, and $\lbrack B-R+1-s_\ell,B+R\rbrack$ partition $\lbrack -R,B+R\rbrack$, yielding $X_{\lbrack -R,B+R\rbrack}=X_L\sqcup X_{\mathcal{M}}\sqcup X_R$ with
\[
  |X_L| = 2kR - \sum_{\ell=1}^k s_\ell,\qquad |X_R| = 2kR + \sum_{\ell=1}^k s_\ell.
\]
For any left row $(i,p)\in\mathcal{R}_L$ ($p\le R-1$) and any letter $x_{\ell,q}$ occurring in row $(i,p)$, part~(1) gives $-R\le q<(R-1)+r<2R<4R-r<B-R+1-s_\ell$, so $x_{\ell,q}\notin X_R$; by~(2) we also have $x_{\ell,q}\notin X_{\mathcal{M}}$, forcing $x_{\ell,q}\in X_L$. Symmetrically, every row of $\mathcal{R}_R$ uses only letters of $X_R$ and $G$.

Because the finite cut starts at the basis $X_{\lbrack -R,B+R\rbrack}$ and applies only ordinary moves, the full resulting tuple $(\mathcal{R}_L,\mathcal{M},\mathcal{R}_R)$ is exact in $G*F(X_L\sqcup X_{\mathcal{M}}\sqcup X_R)$. Retracting $X_{\mathcal{M}}\sqcup X_R\to 1$ sends $\mathcal{M}$ and $\mathcal{R}_R\subset\ker(\pi_{X_R})$ to $1$ and maps $\ker(\pi_{X_{\lbrack -R,B+R\rbrack}})$ onto $\ker(\pi_{X_L})$, so $\nc{\mathcal{R}_L}_{G*F(X_L)}=\ker(\pi_{X_L})$. Quotienting $G*F(X_L)$ by $G$ and abelianizing shows that the $|\mathcal{R}_L|=2kR$ rows of $\mathcal{R}_L$ generate $F(X_L)^{\mathrm{ab}}\cong\Z^{|X_L|}$, whence $|X_L|\le 2kR$ and $\sum_{\ell=1}^k s_\ell\ge 0$. Applying the symmetric retraction to $G*F(X_R)$ gives $|X_R|\le 2kR$ and $\sum_{\ell=1}^k s_\ell\le 0$. Therefore $\sum_{\ell=1}^k s_\ell=0$ and $|X_L|=|X_R|=2kR$, so $P$ (the $2kR$ left rows) and $Q$ (the $2kR$ right rows) are balanced exact tuples over $G$. Destabilizing the $k(B-2R+1)$ isolated basis pairs of $\mathcal{M}$ yields $\lbrack P\rbrack+\lbrack Q\rbrack=\lbrack(P,Q,X_{\mathcal{M}})\rbrack=\lbrack X_{\lbrack -R,B+R\rbrack}\rbrack=0$ in $M(G)$.

For~(4), set $B=6R$, so $X_{\lbrack -R,7R\rbrack}$ has $N=k(8R+1)$ letters and $\mathcal{M}$ has $k(4R+1)$ rows. Order the initial basis slots as $(X_L,X_R,X_{\mathcal{M}})$. Each of the $m$ right-product steps in $g$ updates at most $|\lbrack a_j,6R+b_j\rbrack|\le|\lbrack -R,7R\rbrack|=8R+1$ recipients, costing at most $(8R+1)m$ right products in total. At the end of the cut execution, the $2kR$ slots of $\mathcal{R}_L$ hold $P$, the $2kR$ slots of $\mathcal{R}_R$ hold $Q$, and the $k(4R+1)$ slots $(i,p)\in\mathcal{M}$ hold the bijection $(i,p)\mapsto x_{i,p-s_i}\in X_{\mathcal{M}}$. Choose a permutation $\sigma\in S_N$ mapping $\mathcal{R}_L$ onto the $2kR$ initial $X_L$-slots, mapping $\mathcal{R}_R$ onto the $2kR$ initial $X_R$-slots, and sending each $(i,p)\in\mathcal{M}$ to the initial slot of $x_{i,p-s_i}\in X_{\mathcal{M}}$. By Lemma~\ref{lem:derived}(2), $\sigma$ requires at most $3(N-1)$ right products and yields $(P,Q,X_{\mathcal{M}})$ with every row of $X_{\mathcal{M}}$ restored in place.
\end{proof}

\begin{lemma}\label{lem:cut-independence}
For a fixed loop $g$ of rank $k\ge 1$ over $G$, the left and right stable classes $T(g)=\lbrack P\rbrack\in U(M(G))$ and $T'(g)=\lbrack Q\rbrack=-T(g)\in U(M(G))$ produced by Proposition~\ref{prop:cut-exactness} are independent of the step cuts $(a_j,b_j)_{j=1}^S$, the margin $R\ge 3r$, and the width $B\ge 6R$. Moreover, $T(\iota_k(g))=T(g)$ when an unused free letter and row are adjoined.
\end{lemma}
\begin{proof}
Fix $(a_j,b_j)_{j=1}^S$ first. If $R\ge 3r$ is held fixed and $B\ge 6R$ is increased to $B'=B+\Delta$ ($\Delta>0$), every index in the causal cone of $\mathcal{R}_L$ is strictly below $2R<B-r\le B+b_j<B'+b_j$, so the left tuple $P$ on $X_L$ is literally unchanged (and $Q$ merely shifts $x_{\ell,q}\mapsto x_{\ell,q+\Delta}$). Next, to compare $R\ge 3r$ with a larger margin $R'>R$, choose a common width $B\ge 6R'$. The active recipient intervals $\lbrack a_j,B+b_j\rbrack$ are identical for $(R,B)$ and $(R',B)$; in the larger run, rows $(i,p)$ with $-R'\le p<-R$ are never touched and remain $x_{i,p}$, while rows $(i,p)$ with $R\le p\le R'-1$ satisfy $r\le p\le B-r$ and end at the isolated single letters $x_{i,p-s_i}$, none of which occurs in the outputs of the old left rows by part~(2) of Proposition~\ref{prop:cut-exactness}. Destabilizing these additional single-letter pairs identifies $\lbrack P_{R',B}\rbrack=\lbrack P_{R,B}\rbrack$.

For an empty path there is only one schedule. Otherwise compare two cut schedules $(a_j,b_j)$ and $(a'_j,b'_j)$. First change $a$ to $a'$ with $b$ fixed. Put $r=\max(r(a,b),r(a',b))$ and choose $R\ge3r$, $B\ge 6R$. Every index in the causal cone of the right block $\mathcal{R}_R$ exceeds $(B-R+1)-r>4R>r>\max_j(a_j,a'_j)$, so the left inequality $p\ge a_j$ or $p\ge a'_j$ is vacuous throughout that cone and the right tuple $Q$ on $X_R$ is identical in both runs. Hence $T'_{(a,b)}(g)=T'_{(a',b)}(g)$; since $T+T'=0$ and inverses in $M(G)$ are unique, $T_{(a,b)}(g)=T_{(a',b)}(g)$. Varying the right endpoints from $(a'_j,b_j)$ to $(a'_j,b'_j)$ under common sufficiently large $(R,B)$ similarly leaves the causal cone of $\mathcal{R}_L$ below $2R<\min_j(B+b_j,B+b'_j)$, so $P$ is identical and $T_{(a',b)}(g)=T_{(a',b')}(g)$. Finally, in $\iota_k(g)$ row $k+1$ has $s_{k+1}=0$ and is never modified or referenced, contributing only the $2R$ isolated basis pairs $(x_{k+1,p})_{p=-R}^{R-1}$ to the left block.
\end{proof}

\begin{example}\label{ex:opposite-shifts}
Take $k=2$, a coefficient element $c\in G$, and the $22$-step loop $g$ on $(x_1,x_2)$ in $(G\times\gen{t})*F(x_1,x_2)$ formed by conjugating row~$1$ by $c(t^{-2}x_2 t^2)c^{-1}$ and immediately by its inverse, conjugating row~$2$ by $t$, swapping rows~$1$ and~$2$ by the eight steps specified below ($3$ products), conjugating row~$2$ by $t^{-1}$, swapping rows~$1$ and~$2$ again ($3$ products), conjugating row~$1$ by $t$, and conjugating row~$2$ by $t^{-1}$. In each swap insert two consecutive inversions of row~$1$ just after the third arrow of~\eqref{eq:swap}. This gives $2+1+8+1+8+2=22$ steps. The extra inversions cancel before taking a cut, but have separate cut windows. Using~\eqref{eq:swap} unchanged would give an $18$-step path. On $(x_1,x_2)$, the two initial conjugations cancel, the middle sequence $(x_1,x_2)\mapsto(x_1,\act{t}{x_2})\mapsto(\act{t}{x_2},x_1)\mapsto(\act{t}{x_2},\act{t^{-1}}{x_1})\mapsto(\act{t^{-1}}{x_1},\act{t}{x_2})$ shifts the two generators in opposite directions, and the final two $t^{\pm 1}$-conjugations return the tuple to $(x_1,x_2)$, so $g$ closes with $m=6$ right products. Following the counter schedule of Lemma~\ref{lem:kernel-unwrap}, however, row~$1$ receives only the final $+1$ shift while row~$2$ receives $+1-1-1=-1$, so the final counters are $(s_1,s_2)=(+1,-1)$ with $s_1+s_2=0$. Under any finite cut with margin $R\ge 3r$, the left block $\mathcal{R}_L$ has $2R$ rows of each type, while $X_L$ draws $2R-1$ letters $x_{1,q}$ ($-R\le q\le R-2$) of type~$1$ and $2R+1$ letters $x_{2,q}$ ($-R\le q\le R$) of type~$2$, totaling $|X_L|=4R=|\mathcal{R}_L|$. Varying the step cuts $(a_j,b_j)\in\{-1,0,1\}^2$ can break the cancellation of the first two conjugations near the boundary so that evaluated end rows differ from $x_{i,p-s_i}$, while all middle letters $X_{\mathcal{M}}$ remain completely absent from $\mathcal{R}_L$ and $\mathcal{R}_R$.
\end{example}

\section{Additivity, effect descent, reversal, and the converse}\label{sec:hom}

We now prove that $T$ is additive under path concatenation, vanishes on loops of identity formal effect, sends path reversal to negation, descends to $\mathcal{L}(G)$, and surjects onto $U(M(G))$ with the claimed $2c$-product converse.

\begin{lemma}\label{lem:additivity}
For any rank $k\ge 1$, the empty loop $e$ satisfies $T(e)=0$, and for any two loops $g_1,g_2$ of rank $k$ over $G$ their concatenation $g_1 g_2$ satisfies
\[
  T(g_1 g_2) = T(g_1) + T(g_2) \quad\text{in } U(M(G)).
\]
\end{lemma}
\begin{proof}
For the empty loop $e$ ($S=0$, $s_i=0$), no row is modified, so $P=X_L$ and $T(e)=\lbrack X_L\rbrack=0$. Now let $g_1$ and $g_2$ be loops of rank $k$ over $G$. Run separately with uniform cuts ($a_j=b_j=0$), let $g_1$ have final counters $s_i^{(1)}$ ($1\le i\le k$), causal radius $r_1$, and margin $R_1=3r_1$, and let $g_2$ have running counters $s_i^{(2)}$, final counters $\bar{s}_i^{(2)}$, causal radius $r_2$, and margin $R_2=3r_2$. Choose an integer translation offset
\begin{equation}\label{eq:D-gap}
  D > 2(R_1+R_2) + \max_{1\le i\le k}\bigl|s_i^{(1)}\bigr|.
\end{equation}
For the concatenated loop $g_1 g_2$, assign uniform step cuts $a_j=b_j=0$ to every step $j$ of $g_1$, and for each step $j$ of $g_2$, whose unique recipient row has type $i=i(j)\in\{1,\dots,k\}$, assign the translated step cuts
\[
  a_j = D + s_i^{(1)},\qquad b_j = D + s_i^{(1)}.
\]
Thus a row $(i,p)$ of type $i$ is an active recipient at step $j$ of $g_2$ precisely when its local index $q=p-D-s_i^{(1)}$ satisfies $0\le q\le B$. Let $r_{12}$ be the causal radius~\eqref{eq:cut-constants} of $g_1 g_2$ with these step cuts, choose an enlarged common margin $R$ satisfying both
\begin{equation}\label{eq:common-margin}
  R \ge 3r_{12} \qquad\text{and}\qquad R > D + \max_{1\le i\le k}\bigl|s_i^{(1)}\bigr| + R_2,
\end{equation}
and set $B=6R$, so that both right-end regions lie far beyond the two left blocks and both left blocks sit inside the common left window $\lbrack -R,R-1\rbrack$.

Execute the finite cut of $g_1 g_2$ on $X_{\lbrack -R,B+R\rbrack}$. At the end of the $g_1$ phase (run on $\lbrack 0,B\rbrack$ with $B\ge 6R>6R_1$):
\begin{itemize}
\item rows $(i,p)$ with $-R\le p\le -R_1-1$ are untouched and hold $x_{i,p}$;
\item rows $(i,p)$ with $-R_1\le p\le R_1-1$ hold the exact left block $P_1$ of $g_1$ on $X_{L,1}=\{x_{\ell,u}:-R_1\le u\le R_1-1-s_\ell^{(1)}\}$; and
\item every row $(i,p)$ with $r_1\le p\le B-r_1$ holds the single letter $x_{i,p-s_i^{(1)}}$.
\end{itemize}
Now examine the $g_2$ phase through the reindexing $p=D+q+s_i^{(1)}$. During $g_2$, every active recipient satisfies $p\ge D+s_i^{(1)}>2(R_1+R_2)>R_1$, so no row with $p\le R_1-1$ is ever modified during $g_2$ and $P_1$ survives unchanged. Meanwhile, for every local index $q\in\lbrack -2R_2,2R_2\rbrack$ (covering the entire left block $\lbrack -R_2,R_2-1\rbrack$ of $g_2$ and its causal cone), inequalities~\eqref{eq:D-gap} and~\eqref{eq:common-margin} give
\[
  r_1 < R_1 < 2R_1 < D - 2R_2 - \max_i\bigl|s_i^{(1)}\bigr| \le p \le R + R_2 < 2R < B - r_1.
\]
Hence at the start of $g_2$, row $(i,D+q+s_i^{(1)})$ holds the single letter
\[
  x_{i,(D+q+s_i^{(1)})-s_i^{(1)}} = x_{i,D+q}.
\]
At each step of $g_2$, the cumulative counter of $g_1 g_2$ is $s_i=s_i^{(1)}+s_i^{(2)}$. For a right product on recipient $(i,p)$ ($p=D+q+s_i^{(1)}$) with donor type $j'$, the donor label in $g_1 g_2$ is
\begin{equation}\label{eq:donor-shift}
  p + \bigl(s_{j'}^{(1)}+s_{j'}^{(2)}\bigr) - \bigl(s_i^{(1)}+s_i^{(2)}\bigr)
  = D + \bigl(q + s_{j'}^{(2)} - s_i^{(2)}\bigr) + s_{j'}^{(1)},
\end{equation}
which is the exact translated label of the separate $g_2$ donor $(j',q+s_{j'}^{(2)}-s_i^{(2)})$. For a conjugation on $(i,p)$ by $D_{\mathrm{conj}}$ of $t$-exponent $d$, after updating $s_i^{(2)}$ to include $d$, the kernel conjugator~\eqref{eq:kernel-conj} in $g_1 g_2$ is
\[
  t^{p-(s_i^{(1)}+s_i^{(2)})}\bigl(D_{\mathrm{conj}}t^{-d}\bigr)t^{-(p-(s_i^{(1)}+s_i^{(2)}))}
  = t^{D+q-s_i^{(2)}}\bigl(D_{\mathrm{conj}}t^{-d}\bigr)t^{-(D+q-s_i^{(2)})},
\]
which shifts every free letter $x_{\ell,u}$ of the separate $g_2$ kernel conjugator at local label $q$ to $x_{\ell,D+u}$. Because $B\ge 6R>6R_2$ places the right cut $q\le B$ outside the causal cone of $\lbrack -R_2,R_2-1\rbrack$, induction over the steps of $g_2$ shows that the rows $\{(i,D+q+s_i^{(1)}):1\le i\le k,\,-R_2\le q\le R_2-1\}$ end at the exact left block $P_2^{(D)}$ of $g_2$ (margin $R_2$) with every free letter $x_{\ell,u}$ shifted to $x_{\ell,D+u}$, using the alphabet $X_{L,2}^{(D)}=\{x_{\ell,D+u}:-R_2\le u\le R_2-1-\bar{s}_\ell^{(2)}\}$.

By~\eqref{eq:D-gap}, $D-R_2>R_1-1+\max_\ell|s_\ell^{(1)}|$, so $X_{L,1}$ and $X_{L,2}^{(D)}$ are disjoint, and by~\eqref{eq:common-margin}, $D+s_i^{(1)}+R_2-1\le R-1$, so the entire translated block $P_2^{(D)}$ lies inside the common left rows $\mathcal{R}_L=\{(i,p):-R\le p\le R-1\}$. Every remaining row $(i,p)\in\mathcal{R}_L$ outside $\lbrack -R_1,R_1-1\rbrack$ and $\lbrack D+s_i^{(1)}-R_2,D+s_i^{(1)}+R_2-1\rbrack$ falls into one of three strips:
\begin{enumerate}
\item $-R\le p\le -R_1-1$, untouched by both phases and holding $x_{i,p}$;
\item $R_1\le p\le D+s_i^{(1)}-R_2-1$, left at $x_{i,p-s_i^{(1)}}$ by $g_1$ and untouched by $g_2$ (since $q\le -R_2-1<0$);
\item $D+s_i^{(1)}+R_2\le p\le R-1$, where $R_2\le q<R$ and the final row is $x_{i,D+q-\bar{s}_i^{(2)}}=x_{i,p-s_i^{(1)}-\bar{s}_i^{(2)}}$. Indeed its local dependencies have levels between $q-r_2$ and $q+r_2$, strictly within $(0,B)$. Their labels in the first window range between $D-\max_i|s_i^{(1)}|$ and $D+R+r_2+\max_i|s_i^{(1)}|<2R$. The first phase thus supplies exactly the requisite translated letters throughout this calculation.
\end{enumerate}
These three collections of single letters partition $X_L\setminus(X_{L,1}\sqcup X_{L,2}^{(D)})$ into distinct isolated basis pairs. Destabilizing them from the common left block leaves $(P_1,P_2^{(D)})$ on $X_{L,1}\sqcup X_{L,2}^{(D)}$, proving $T(g_1 g_2)=\lbrack P_1\rbrack+\lbrack P_2^{(D)}\rbrack=T(g_1)+T(g_2)$ by Lemma~\ref{lem:cut-independence}.
\end{proof}

We next prove identity-effect descent directly, before deducing the reversal identity, so that no step relies on $T(g^{-1})=-T(g)$ prematurely. Note that a loop $g$ of identity effect ($\Phi_g=\id$) can still have nonzero final counters $s_i$ satisfying $\sum_{i=1}^k s_i=0$ (for example, swapping rows~$1$ and~$2$, conjugating row~$1$ by $t$, swapping back, and conjugating row~$2$ by $t^{-1}$ induces $\Phi_g=\id$ with $(s_1,s_2)=(+1,-1)$).

\begin{lemma}\label{lem:identity-descent}
If $g$ is a loop of rank $k\ge 1$ over $G$ whose formal effect on $\Gamma_k*F(Y_k)$ is the identity ($\Phi_g=\id$), then $T(g)=0$ in $U(M(G))$.
\end{lemma}
\begin{proof}
Fix uniform step cuts $a_j=b_j=0$, margin $R=3r$, and width $B=6R$ for $g$. By Proposition~\ref{prop:cut-exactness}(3), the evaluated finite cut on $X_{\mathrm{all}}=X_{\lbrack -R,B+R\rbrack}$ produces final counters $s_1,\dots,s_k$ with $\sum_{i=1}^k s_i=0$ and left exact tuple $P=(P_{i,p})_{(i,p)\in\mathcal{R}_L}$ in $G*F(X_L)$.

Set $H=G*F(X_{\mathrm{all}})$, keeping all actual letters $x_{i,p}$ as fixed constants in $H$, and adjoin the finite formal symbol alphabet
\[
  Y_{\mathrm{all}} = \bigl\{\,y_{i,p} : 1\le i\le k,\ -R\le p\le B+R\,\bigr\}
\]
disjoint from $H$. Partition $Y_{\mathrm{all}}$ on the source side into $Y_L^{\mathrm{src}}=\{y_{i,p}:-R\le p\le R-1\}$, $Y_{\mathcal{M}}^{\mathrm{src}}=\{y_{i,p}:R\le p\le B-R\}$, and $Y_R^{\mathrm{src}}=\{y_{i,p}:B-R+1\le p\le B+R\}$, and on the target side into
\begin{align*}
  Y_L^{\mathrm{tgt}} &= \bigl\{\,y_{\ell,q} : 1\le\ell\le k,\ -R\le q\le R-1-s_\ell\,\bigr\},\\
  Y_{\mathcal{M}}^{\mathrm{tgt}} &= \bigl\{\,y_{\ell,p-s_\ell} : 1\le\ell\le k,\ R\le p\le B-R\,\bigr\},\\
  Y_R^{\mathrm{tgt}} &= \bigl\{\,y_{\ell,q} : 1\le\ell\le k,\ B-R+1-s_\ell\le q\le B+R\,\bigr\}.
\end{align*}
Because $\sum_{\ell=1}^k s_\ell=0$, we have $|Y_L^{\mathrm{src}}|=2kR=|Y_L^{\mathrm{tgt}}|$ and $|Y_R^{\mathrm{src}}|=2kR=|Y_R^{\mathrm{tgt}}|$.

Execute the same finite cut of $g$ starting from the formal basis tuple $(y_{i,p})_{(i,p)}$ in $H*F(Y_{\mathrm{all}})$, using the exact same kernel conjugators $C_{i,p}^{(j)}\in H$. Because each step is an inversion, a right product between distinct symbol rows, or a conjugation by an element of $H$, the end-to-end substitution defines an automorphism $\Psi\in\Aut(H*F(Y_{\mathrm{all}}))$ fixing $H$ pointwise and satisfying $\pi_{Y_{\mathrm{all}}}\circ\Psi=\pi_{Y_{\mathrm{all}}}$, where $\pi_{Y_{\mathrm{all}}}\colon H*F(Y_{\mathrm{all}})\to H$ kills $Y_{\mathrm{all}}$. Moreover, under the evaluation homomorphism $\ev\colon H*F(Y_{\mathrm{all}})\to H$ fixing $H$ and sending $y_{i,q}\mapsto x_{i,q}$, the symbolic execution projects step by step onto the evaluated finite cut, so $\ev(\Psi(y_{i,p}))=P_{i,p}\in G*F(X_L)$ for every $(i,p)\in\mathcal{R}_L$.

Since $C_{i,p}^{(j)}\in H$ contains no formal symbols $y_{\ell,q}$, the causal-cone and $2r$-separation arguments of Proposition~\ref{prop:cut-exactness}(1)--(3) apply verbatim to the formal symbols occurring in $\Psi(y_{i,p})$:
\begin{itemize}
\item for $r\le p\le B-r$, viewing $y_{i,h}$ as $t^h y_i t^{-h}$ in the analogous unwrapping with both alphabets free, row $(i,p)$ undergoes the uncut translated formal path and ends at $\act{t^{p-s_i}}{(\Phi_g(y_i))}=\act{t^{p-s_i}}{y_i}=y_{i,p-s_i}$ because $\Phi_g=\id$; in particular $\Psi$ maps $Y_{\mathcal{M}}^{\mathrm{src}}$ bijectively onto $Y_{\mathcal{M}}^{\mathrm{tgt}}$;
\item no symbol of $Y_{\mathcal{M}}^{\mathrm{tgt}}$ occurs in $\Psi(y)$ for $y\in Y_L^{\mathrm{src}}\sqcup Y_R^{\mathrm{src}}$, and symbol-level bounds below $2R$ (on the left) and above $B-2R$ (on the right) give $\Psi(Y_L^{\mathrm{src}})\subset H*F(Y_L^{\mathrm{tgt}})$ and $\Psi(Y_R^{\mathrm{src}})\subset H*F(Y_R^{\mathrm{tgt}})$.
\end{itemize}
Equivalently, after quotienting the source $H*F(Y_{\mathrm{all}})$ by $\nc{Y_{\mathcal{M}}^{\mathrm{src}}}$ and the target by $\nc{Y_{\mathcal{M}}^{\mathrm{tgt}}}$, $\Psi$ restricts to $H$-homomorphisms $\Psi_L\colon H*F(Y_L^{\mathrm{src}})\to H*F(Y_L^{\mathrm{tgt}})$ and $\Psi_R\colon H*F(Y_R^{\mathrm{src}})\to H*F(Y_R^{\mathrm{tgt}})$. Restriction of the ambient automorphism $\Psi$ shows that $\Psi_L$ is injective. To see that $\Psi_L$ is surjective, compose $\Psi$ with the retraction $q_L^{\mathrm{tgt}}\colon H*F(Y_{\mathrm{all}})\twoheadrightarrow H*F(Y_L^{\mathrm{tgt}})$ fixing $H*F(Y_L^{\mathrm{tgt}})$ and killing $Y_{\mathcal{M}}^{\mathrm{tgt}}\sqcup Y_R^{\mathrm{tgt}}$: on $Y_{\mathcal{M}}^{\mathrm{src}}$ we have $q_L^{\mathrm{tgt}}(\Psi(y_{i,p}))=q_L^{\mathrm{tgt}}(y_{i,p-s_i})=1$, and on $Y_R^{\mathrm{src}}$ we have $\Psi(y)\in H*F(Y_R^{\mathrm{tgt}})$ where $q_L^{\mathrm{tgt}}$ agrees with $\pi_{Y_{\mathrm{all}}}$, giving $q_L^{\mathrm{tgt}}(\Psi(y))=\pi_{Y_{\mathrm{all}}}(\Psi(y))=\pi_{Y_{\mathrm{all}}}(y)=1$. Since $q_L^{\mathrm{tgt}}\circ\Psi$ is surjective and kills $Y_{\mathcal{M}}^{\mathrm{src}}\sqcup Y_R^{\mathrm{src}}$, its image $\Psi_L(H*F(Y_L^{\mathrm{src}}))$ equals $H*F(Y_L^{\mathrm{tgt}})$.

Choose any bijection $\sigma_0\colon Y_L^{\mathrm{src}}\xrightarrow{\sim}Y_L^{\mathrm{tgt}}$ and extend it by $\id_H$ to $\widehat{\sigma}_0\colon H*F(Y_L^{\mathrm{src}})\xrightarrow{\sim}H*F(Y_L^{\mathrm{tgt}})$. Then $\varphi_L=\Psi_L\circ\widehat{\sigma}_0^{-1}\in\Aut(H*F(Y_L^{\mathrm{tgt}}))$ fixes $H$ pointwise and preserves the projection killing $Y_L^{\mathrm{tgt}}$. Because $Y_L^{\mathrm{tgt}}$ is finite, Lemma~\ref{lem:effect} produces an ordinary path in $H*F(Y_L^{\mathrm{tgt}})$ (with conjugators in $H$) from the basis tuple $Y_L^{\mathrm{tgt}}$ to $(\varphi_L(y))_{y\in Y_L^{\mathrm{tgt}}}$, and permuting those $2kR$ rows by $\sigma_0$ via Lemma~\ref{lem:derived}(2) reaches $(\Psi(y_{i,p}))_{(i,p)\in\mathcal{R}_L}$.

Finally, define the homomorphism $\rho_L\colon H*F(Y_L^{\mathrm{tgt}})\to G*F(X_L)$ fixing $G$ and $X_L$ pointwise, sending $X_{\mathcal{M}}\sqcup X_R\to 1$, and evaluating each $y_{\ell,q}\in Y_L^{\mathrm{tgt}}$ at $x_{\ell,q}\in X_L$. Let $q_{X_L}\colon H\to G*F(X_L)$ fix $G*F(X_L)$ and kill $X_{\mathcal{M}}\sqcup X_R$. Checking all generators of $H$ and $Y_L^{\mathrm{tgt}}$ shows $\rho_L=(q_{X_L}\circ\ev)|_{H*F(Y_L^{\mathrm{tgt}})}$. Pushing the symbolic ordinary path forward under $\rho_L$ via Lemma~\ref{lem:derived}(5) carries the basis $\rho_L(Y_L^{\mathrm{tgt}})=X_L$ in $G*F(X_L)$ to the tuple with entries
\[
  \rho_L(\Psi(y_{i,p})) = q_{X_L}(\ev(\Psi(y_{i,p}))) = q_{X_L}(P_{i,p}) = P_{i,p},
\]
since $P_{i,p}\in G*F(X_L)$. Thus $P$ is ordinarily equivalent to the basis $X_L$ in $G*F(X_L)$, giving $T(g)=\lbrack P\rbrack=0$.
\end{proof}

\begin{corollary}\label{cor:reversal-descent}
For every loop $g$ of rank $k\ge 1$ over $G$, its reversed loop $g^{-1}$ satisfies $T(g)+T(g^{-1})=0$ in $U(M(G))$, so $T(g^{-1})=-T(g)$. Whenever two loops $g_1,g_2$ of rank $k$ have equal formal effect ($\Phi_{g_1}=\Phi_{g_2}$), $T(g_1)=T(g_2)$, and $T$ induces a well-defined group homomorphism $T\colon\mathcal{L}(G)\to U(M(G))$.
\end{corollary}
\begin{proof}
By Definition~\ref{def:loops} and Lemma~\ref{lem:derived}(3), $g^{-1}$ is a loop at $x$ with $\Phi_{g g^{-1}}=\Phi_g\circ\Phi_g^{-1}=\id$. Applying Lemma~\ref{lem:additivity} and Lemma~\ref{lem:identity-descent} yields
\[
  T(g) + T(g^{-1}) = T(g g^{-1}) = 0.
\]
If $\Phi_{g_1}=\Phi_{g_2}$, then $\Phi_{g_1 g_2^{-1}}=\Phi_{g_1}\circ\Phi_{g_2}^{-1}=\id$, so $0=T(g_1 g_2^{-1})=T(g_1)+T(g_2^{-1})=T(g_1)-T(g_2)$, proving $T(g_1)=T(g_2)$. Compatibility with $\iota_k$ in Lemma~\ref{lem:cut-independence} completes descent to $\mathcal{L}(G)=\varinjlim_{k\ge 1}\mathcal{L}_k(G)$.
\end{proof}

\begin{remark}\label{rem:nonformal-descent}
Here is a linear comparison showing why identity effect alone is inadequate in other settings. Work over $\mathbb F_7[t,t^{-1}]$ and write $e_{ij}(u)$ for adding $u$ times row $j$ to row $i$. Read the following words in chronological order, reversing the list and negating all coefficients for an inverse. With the elementary words used for Steinberg symbols~\cite[III, Definition~5.10 and Example~5.10.1]{Weibel2013}, set
\[
 w(u)=e_{12}(u)e_{21}(-u^{-1})e_{12}(u),\qquad h(u)=w(u)w(-1).
\]
The word $w(u)$ sends $(a,b)$ to $(u b,-u^{-1}a)$, so $h(u)$ sends it to $(u^{-1}a,ub)$. Thus $h(2)h(t)h(2t)^{-1}$ acts as the identity. Only this word calculation is needed.

In a cut, a coefficient $c t^e$ at recipient level $p$ reads its donor at $p+e$ with coefficient $c$. Run $h(2)$ at levels $0,\ldots,B$ with $B\ge1$. Use the same levels for the adjacent cancelling words $w(-1)$ and $w(-1)^{-1}$ in the last two factors. Run $w(t)$ and $w(2t)^{-1}$ on the pairs consisting of row~1 at $p$ and row~2 at $p+1$ for $0\le p<B$. On each such pair the latter two words together multiply by $(2,2^{-1})$, cancelling $h(2)$. The unmatched second row at $0$ has multiplier $2$, and the unmatched first row at $B$ has multiplier $2^{-1}=4$. All other rows are fixed. The two end determinants modulo sign therefore have representatives $(2,3)$ in $\mathbb F_7^\times/\{\pm1\}$. Neither is trivial under ordinary linear additions, sign changes, permutations and adjoining identity rows. The empty path has the same full effect and trivial end determinants. Consequently each restricted end map fails to factor into these operations, even though the full finite transformation has determinant one.
\end{remark}

We complete the proof of Theorem~\ref{thm:main} by proving the quantitative converse and surjectivity onto $U(M(G))$.

\begin{proposition}\label{prop:converse}
Let $P(x)$ on $X=(x_1,\dots,x_{k_1})$ and $Q(z)$ on $Z=(z_1,\dots,z_{k_2})$ be exact tuples over $G$ on disjoint finite alphabets with $k=k_1+k_2\ge 1$, and let $\beta$ be an ordinary path of $c$ right products in $G*F(X,Z)$ from the free basis $(X,Z)$ to $(P(x),Q(z))$. Then there exists a loop $\gamma_\beta$ in $\Gamma_k=(G\times\gen{t})*F(X,Z)$ of $2c$ right products satisfying $T(\lbrack\gamma_\beta\rbrack)=\lbrack Q\rbrack$ in $U(M(G))$, and a loop of $2c$ right products satisfying $T=\lbrack P\rbrack$ obtained by reversing the factor order $(P,Q)\leftrightarrow(Q,P)$ (or by path reversal $\gamma_\beta^{-1}$). In particular, $T\colon\mathcal{L}(G)\to U(M(G))$ is surjective.
\end{proposition}
\begin{proof}
Work in $\Gamma_k=(G\times\gen{t})*F(X,Z)$, and let $\tau_Z\in\Aut(\Gamma_k)$ fix $G\times\gen{t}$ and $X$ pointwise while mapping each $z_r\mapsto\act{t}{z_r}=t z_r t^{-1}$ ($1\le r\le k_2$). Because $t$ commutes elementwise with $G$, conjugating any word $w(z)\in G*F(Z)$ by $t$ fixes every $G$-factor and replaces every letter $z_r^{\pm 1}$ by $(\act{t}{z_r})^{\pm 1}$, so $\act{t}{(Q_r(z))}=Q_r(\act{t}{z})=\tau_Z(Q_r(z))$ for $1\le r\le k_2$, while $\tau_Z(P_i(x))=P_i(x)$ for $1\le i\le k_1$.

By Lemma~\ref{lem:derived}(3) and~(5), $\beta^{-1}$ carries $(P(x),Q(z))\leadsto(X,Z)$ in $G*F(X,Z)$ at product cost $c$, and pushing $\beta^{-1}$ forward along $\tau_Z$ yields an ordinary path $\tau_Z(\beta^{-1})$ in $\Gamma_k$ of product cost $c$ carrying $(P(x),Q(\act{t}{z}))\leadsto(X,\act{t}{z})$ (obtained by replacing $z$ with $\act{t}{z}$ throughout all conjugators of $\beta^{-1}$). Define $\gamma_\beta$ on $(X,Z)$ by four consecutive stages:
\begin{enumerate}
\item execute $\beta\colon(X,Z)\leadsto(P(x),Q(z))$ ($c$ products; no $t$ occurs, so all counters remain $0$);
\item conjugate each of the $k_2$ rows of the second block by $t$, reaching $(P(x),\act{t}{Q(z)})=(P(x),Q(\act{t}{z}))$ ($0$ products; $X$-counters stay $0$ and $Z$-counters become $+1$);
\item execute $\tau_Z(\beta^{-1})\colon(P(x),Q(\act{t}{z}))\leadsto(X,\act{t}{z})$ ($c$ products; every conjugator $\tau_Z(h)$ has $\varepsilon_t(\tau_Z(h))=0$, so $X$-counters stay $0$ and $Z$-counters stay $+1$);
\item conjugate each of the $k_2$ rows of the second block by $t^{-1}$, returning $(X,\act{t}{z})\leadsto(X,Z)$ ($0$ products; $Z$-counters return to $0$).
\end{enumerate}
Thus $\gamma_\beta$ is a loop at $(X,Z)$ using $c+0+c+0=2c$ right products.

To evaluate $T(\lbrack\gamma_\beta\rbrack)$, assign step-dependent cuts as follows: in Stages~1, 2, and~4 set $a_j=b_j=0$ (recipient levels $0\le p\le B$); in Stage~3 set $a_j=0,b_j=-1$ ($0\le p\le B-1$) whenever the recipient is an $X$-row, and set $a_j=1,b_j=0$ ($1\le p\le B$) whenever the recipient is a $Z$-row. Choose admissible $R\ge 3r$ and $B\ge 6R$ as in Definition~\ref{def:cut-parameters}.

During Stage~1 all counters are $0$ and no $t$ appears, so levels evolve independently: rows at $0\le p\le B$ become $(P(x_p),Q(z_p))$ while rows at $p<0$ or $p>B$ stay $(x_p,z_p)$. Stage~2 applies the trivial kernel conjugator $C_{i,p}=1$ (Lemma~\ref{lem:kernel-unwrap}) and updates $Z$-counters to $+1$. During Stage~3 ($s_X=0$, $s_Z=+1$), for each $0\le p\le B-1$ the $X$-rows at label $p$ pair strictly with the $Z$-rows at label $p+1$: an $X$-recipient at $p$ reads a $Z$-donor at $p+s_Z-s_X=p+1$, a $Z$-recipient at $p+1$ reads an $X$-donor at $(p+1)+s_X-s_Z=p$, and any conjugator $\tau_Z(h(x,z))=h(x,\act{t}{z})\in\ker(\varepsilon_t)$ shifted by $p-s_X=p$ or by $(p+1)-s_Z=p$ evaluates to $h(x_p,z_{p+1})$. Hence Stage~3 executes $\beta^{-1}$ independently on each matched pair $(P(x_p),Q(z_{p+1}))\leadsto(x_p,z_{p+1})$ for $0\le p\le B-1$, while leaving the unmatched end tuples $Q(z_0)$ (at $Z$-label $0$, excluded from $\lbrack 1,B\rbrack$) and $P(x_B)$ (at $X$-label $B$, excluded from $\lbrack 0,B-1\rbrack$) untouched. Stage~4 applies $C_{i,p}=1$ and restores $Z$-counters to $0$. Every row of the left block $\mathcal{R}_L$ except the $k_2$ rows holding $Q(z_0)$ is now an isolated single letter $x_{i,p}$ or $z_{r,p}$, so destabilizing those single letters gives $T(\lbrack\gamma_\beta\rbrack)=\lbrack Q\rbrack$ (and right block $\lbrack P\rbrack$). Simultaneously reindexing the input slots and every recipient and donor of $\beta$ costs no new steps. Applying the same construction to this reordered path on $(Z,X)$ (or passing to $\gamma_\beta^{-1}$ via Corollary~\ref{cor:reversal-descent}) yields a loop of $2c$ right products realizing $\lbrack P\rbrack$.

Finally, for any unit $u\in U(M(G))$, pick disjoint exact representatives $P_0(x)$ of $-u$ and $Q_0(z_0)$ of $u$ (stabilizing $P_0$ by one basis letter if both alphabets are empty so that $k\ge 1$). Lemma~\ref{lem:spares} supplies fresh padding letters $Z_{\mathrm{pad}}$ and an ordinary path $\beta\colon(X,Z_0,Z_{\mathrm{pad}})\leadsto(P_0(x),Q_0(z_0),Z_{\mathrm{pad}})$, and $\gamma_\beta$ then satisfies $T(\lbrack\gamma_\beta\rbrack)=\lbrack(Q_0(z_0),Z_{\mathrm{pad}})\rbrack=\lbrack Q_0\rbrack=u$. Together with Proposition~\ref{prop:cut-exactness}, Lemma~\ref{lem:cut-independence}, Lemma~\ref{lem:additivity}, Lemma~\ref{lem:identity-descent}, and Corollary~\ref{cor:reversal-descent}, this proves Theorem~\ref{thm:main}.
\end{proof}

\begin{example}\label{ex:noncommuting-failure}
The commutation relation $\lbrack t,G\rbrack=1$ in~\eqref{eq:gamma} is essential for the general four-stage recipe of Proposition~\ref{prop:converse}. Already at product cost $c=0$ with $k_1=0$, $k_2=1$, and $Q(z)=\act{a}{z}=a z a^{-1}$ ($a\in G$), if $t$ were freely adjoined to $G$ in $G*\gen{t}*F(z)$ instead of commuting with $G$, executing the four-stage recipe $\beta$ (conjugate by $a$), conjugate by $t$, $\tau_Z(\beta^{-1})$ (conjugate by $a^{-1}$), and conjugate by $t^{-1}$ would transform $z$ into
\[
  t^{-1}a^{-1}t(a z a^{-1})t^{-1}a t = \act{(t^{-1}a^{-1}t a)}{z},
\]
which fails to return to $z$ whenever $a\ne 1$ in $G*\gen{t}$.

For a reproducible nonabelian control let $d=(1\,2\,3)$, $e=(1\,2)$ in $S_3$. The following exchange uses a spare row $v$. Starting with rows $(a,b,v)$ put $u=w$, $y=w^2$, $A=au$, $B'=by$, and $K=[A,B']$, using $[A,B']=AB'A^{-1}B'^{-1}$. For a fixed word $f$ put $g=\act{f}{(K^{-1})}$. The four stages below each cost four products by Lemma~\ref{lem:derived}.
\begin{enumerate}
\item Append the factors of $g=\act{f}{b}\,\act{fy}{a}\,\act{fu}{(b^{-1})}\,\act{f}{(a^{-1})}$ to $v$, giving $\sigma=vg$. The factorization uses $uy=yu$.
\item Prepend $\act{A}{(\sigma^{-1})}$ and then $\sigma$ to $a$, and similarly with $B'$ to $b$, obtaining $a'=\act{\sigma}{A}\,u^{-1}$ and $b'=\act{\sigma}{B'}\,y^{-1}$.
\item With $l=f\sigma^{-1}$, append to $\sigma$ the conjugate by $l$ of the four factors $a',\act{u}{b'},\act{y}{(a'^{-1})},b'^{-1}$ in order. Their unconjugated product is $[a'u,b'y]=\act{\sigma}{K}$, so the appended product is $g^{-1}$, restoring $v$.
\item Prepend $v^{-1}$ to each of $a',b'$ and append $\act{u}{v},\act{y}{v}$ respectively. The output pair is $(\act{g}{A}\,u^{-1},\act{g}{B'}\,y^{-1})$.
\end{enumerate}
Use $v=z_3$ twice, first with $(a,b,w,f)=(x_1,x_2,d,1)$ and then with $(z_1,z_2,e,z_1)$. Conjugate the first row of the first output by $e$ and the first row of the second by $d$. Write $P,Q$ for the resulting pairs. This specifies a path of cost $32$ to $(P,Q,z_3)$. Retraction to each alphabet gives exactness. Shifting $(z_1,z_2,z_3)$ gives a loop of cost $64$ with unmatched blocks $(Q,z_3)$ and $P$ by Proposition~\ref{prop:converse}. In the free extension the shifted first row of $Q$ differs from the word with only its free letters shifted, as its reduced word starts with a nonidentity coefficient. Indeed the unmodified first output for the second exchange starts with $z_1$ by reduction, so the outer $d$ survives. The shifted inverse path is bijective and therefore cannot bring this different input to the required shifted basis.
\end{example}

\section{Verification and reproducibility}\label{sec:checks}

All results in Theorem~\ref{thm:main} are proved mathematically in Sections~\ref{sec:reductions}--\ref{sec:hom} for arbitrary coefficient groups $G$, arbitrary ranks $k\ge 1$, and arbitrary loop lengths. As a deterministic consistency and sign audit on the index arithmetic, margin inequalities, and edge cases, a standalone Python~3.12.3 verification script using only the Python standard library replays five finite test suites summarized in Table~\ref{tab:checks}.

\begin{table}[htbp]
\centering
\caption{Summary of finite deterministic Python verification controls.}\label{tab:checks}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrr@{}}
\toprule
Suite & Target checked & Cases & Outcome \\
\midrule
Opposite shifts & Ex.~\ref{ex:opposite-shifts}, Prop.~\ref{prop:cut-exactness} ($s=(+1,-1)$) & $80$ & $407$ diffs; $0$ leaks \\
Group $G=S_3$ & Prop.~\ref{prop:converse}, Ex.~\ref{ex:noncommuting-failure} ($c=32$) & $3$ & Cost $64$; noncomm.\ fails \\
Concatenation & Lem.~\ref{lem:additivity} ($G=F(c_1,c_2)$) & $40$ & $40/40$ ok; $40/40$ sign catch \\
Identity effect & Lem.~\ref{lem:identity-descent} ($\Phi_g=\id$, $s\ne 0$) & $25$ & $25/25$ target isolation \\
Linear word & Rem.~\ref{rem:nonformal-descent} ($\mathbb{F}_7\lbrack t^{\pm 1}\rbrack$, $I_2$) & $60$ & End dets.\ $(2,3)\ne(1,1)$ \\
\bottomrule
\end{tabular}
\end{table}

Specifically:
\begin{enumerate}
\item \emph{Opposite-shift random step cuts (Example~\ref{ex:opposite-shifts} and Proposition~\ref{prop:cut-exactness}).} For each of $80$ schedules draw one independent pair of pseudorandom offsets per elementary step in chronological order, with each coordinate drawn by \texttt{randint(-1,1)}. For these cut schedules $(a_j,b_j)\in\{-1,0,1\}^2$ (fixed seed $301517$) on the $k=2$, $m=6$ loop with final counters $s=(+1,-1)$ over $G=\Z$ with $c$ a generator, the evaluated and symbolic runs satisfy $|X_L|=|X_R|=4R$, isolate all $2(4R+1)$ middle letters without leakage into $\mathcal{R}_L$ or $\mathcal{R}_R$ and reject zero-shift substitution. In total, $407$ evaluated end rows within $\lbrack 0,B\rbrack$ differ from $x_{i,p-s_i}$. All $80$ evaluated runs restore $(X_L,X_R,X_{\mathcal{M}})\leadsto(P,Q,X_{\mathcal{M}})$ via an explicit final permutation within the budget $(8R+1)m+3(N-1)$.
\item \emph{Nonabelian $G=S_3$ converse and commutation control (Proposition~\ref{prop:converse} and Example~\ref{ex:noncommuting-failure}).} On $G=S_3$ with $k=5$, two $16$-product exchange pairs $P$ (word lengths $14,17$) and $Q$ (word lengths $18,17$) sharing spare row $z_3$ yield $\beta$ of cost $c=32$ and $\gamma_\beta$ of cost $2c=64$. Count one token per free letter or nonidentity coefficient syllable. A short local check uses $B=6$ and levels $-3,\ldots,9$ for matched pairs only, independently of the larger sufficient margin in Definition~\ref{def:cut-parameters}. Exact free-product reduction confirms closure in $(S_3\times\gen{t})*F_5$, literal recovery of $(Q,z_{3,0})$ on the left and $P$ on the right under matched-level cuts, recovery of $P$ on the left at cost $64$ upon reversing the block order, and failure of closure in $S_3*\gen{t}*F_5$.
\item \emph{Evaluated and formal concatenations over nonabelian free coefficients (Lemma~\ref{lem:additivity}).} With seed $20270102$, each first loop uses two six-step swaps and opposite shifts and each second loop uses a product and its inverse between opposite conjugations. Both loops have identity formal effect. Across $20$ evaluated and $20$ formal loop pairs $(g_1,g_2)$ over $G=F(c_1,c_2)$ with nonzero first-loop counters $s^{(1)}$, reindexing by $p=D+q+s_i^{(1)}$ with $D>2(R_1+R_2)+\max_i|s_i^{(1)}|$ and enlarged common margin $R\ge 3r_{12}$ and $R>D+\max_i|s_i^{(1)}|+R_2$ reproduces the disjoint union $(P_1,P_2^{(D)})$ plus the three contiguous single-letter strips in all $40$ runs, whereas mutating the shift sign to $p=D+q-s_i^{(1)}$ fails in all $40$ runs.
\item \emph{Identity-effect loops with nonzero final counters (Lemma~\ref{lem:identity-descent}).} Continuing the same random stream, across $25$ conjugated swap-shift relators $g=u\cdot\mathrm{rel}\cdot u^{-1}$ satisfying $\Phi_g=\id$ with nonzero final counters $s$ ($\sum_i s_i=0$), symbolic truncation verifies $\Psi(Y_{\mathcal{M}}^{\mathrm{src}})=Y_{\mathcal{M}}^{\mathrm{tgt}}$ and $\Psi(Y_L^{\mathrm{src}})\subset H*F(Y_L^{\mathrm{tgt}})$, and $\rho_L$ matches the evaluated left block $P$.
\item \emph{Linear Steinberg-symbol contrast (Remark~\ref{rem:nonformal-descent}).} Across $60$ random step-dependent cuts of the word in Remark~\ref{rem:nonformal-descent} (seed $5$, working levels $-40$ through $70$, recipient endpoints drawn uniformly from $[-4,4]$ and $[26,34]$, split before level $15$) over $\mathbb{F}_7\lbrack t,t^{-1}\rbrack$, the formal matrix effect is $I_2$ while every cut produces left and right determinant classes $(2,3)$ in $\mathbb{F}_7^\times/\{\pm 1\}$.
\end{enumerate}

The tests check particular paths and schedules. In the concatenation test, the sign mutation changes literal row locations. It gives no obstruction to stable equivalence. The last test supplements the explicit matched cut in Remark~\ref{rem:nonformal-descent}.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}